\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr,xcolor}
\usepackage{tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true,bookmarksnumbered=true]{hyperref}
\colorlet{ink}{black}
\definecolor{heading}{gray}{0.14}
\definecolor{slate}{gray}{0.28}
\definecolor{linegray}{gray}{0.40}
\definecolor{fog}{gray}{0.82}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.5ex plus -1ex minus -.2ex}{2.3ex plus .2ex}%
  {\normalfont\Large\bfseries\color{heading}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-3.25ex plus -1ex minus -.2ex}{1.5ex plus .2ex}%
  {\normalfont\large\bfseries\color{heading}}}
\makeatother
\hypersetup{pdftitle={Long edges in CAT(0) spaces},
 pdfauthor={Mack Grenfell},pdfsubject={Sharp expander constants and the role of dimension},
 pdfkeywords={CAT(0), expanders, Ptolemy inequality, geometric dimension},
 linkcolor=slate,citecolor=slate,urlcolor=slate}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{heading}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}

\newcommand{\ind}{\mathbf 1}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\link}{\mathcal L}

\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\allowdisplaybreaks[2]
\begin{document}
\color{ink}
\thispagestyle{first}
\begingroup
\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries\color{ink} Long edges in CAT(0) spaces\par}
\vspace{5pt}
{\color{heading}\large Sharp expander constants and the role of dimension\par}
\vspace{6pt}
{\rmfamily\color{ink}Mack Grenfell\hfill{\color{slate}\small 16 December 2026}\par}
\endgroup\vspace{10pt}
\noindent
\begingroup\small\color{ink}\textbf{Abstract.}
How long can the edges of a regular graph be in a CAT(0) space?
We divide the mean edge length by twice the largest mean distance
between two independent vertices sampled from a common law.
As the norm $\rho$ of normalized adjacency off the constants tends
to zero, the sharp limiting supremum is $1/\sqrt2$.
Every sequence with $\rho\to0$ and girth tending to infinity attains
this limit, whereas complete graphs give $1/2$ in the limit.
The same conclusions hold for Ptolemaic pseudometrics.
For sharpness we realize signed path products in a polyhedral CAT(0)
cone with dimension bounded in terms of the edge parameters alone. For each fixed geometric dimension $d\ge2$, we prove a
strict upper bound below $\sqrt{d/(2d+2)}$ by studying the homology
of ball unions near equality in Jung's inequality.
In dimension two the limiting supremum lies strictly between
$0.56990324$ and $1/\sqrt3$. These examples disprove two geometric
bounds proposed for graph tensors. Separately, under the spectral
hypotheses of Section~\ref{sec:spectral}, the tensor exponent per edge stays
uniformly below $1/\sqrt2$ for $\rho\le1/3+10^{-8}$ over every field.\par\endgroup

\section{The extremal problem}\label{sec:intro}
For a finite graph $G$ with at least one edge and a nonconstant map from its vertices
to a metric space, write $\dd$ for the resulting distance table. Set
\[
 C(\dd)=2\max_{\lambda_i\ge0,\ \sum_i\lambda_i=1}
                  \sum_{i,j}\lambda_i\lambda_j\dd_{ij},
 \qquad
 L(G,\dd)=\frac{\sum_{\{i,j\}\in E(G)}\dd_{ij}}{|E(G)|\,C(\dd)} .
\]
The independent draws may agree, and different vertices may have the same image.
Equal masses on two vertices give
$C(\dd)\ge\max_{ij}\dd_{ij}$, so the ratio is scale invariant and at most one.
Write $L_d(G)$ for the supremum over CAT(0) spaces of geometric dimension
at most $d$, $L_\infty(G)$ for the unrestricted CAT(0) supremum and
$L_{\rm P}(G)$ for the supremum over Ptolemaic pseudometrics. A pseudometric is Ptolemaic if
\[
  \dd_{ij}\dd_{kl}\le\dd_{ik}\dd_{jl}+\dd_{il}\dd_{jk}
  \qquad\text{for all } i,j,k,l .
\]
We allow incomplete targets. By geometric dimension we mean the supremum
of the covering dimensions of compact subsets. For complete CAT(0) spaces
this agrees with Kleiner's definition \cite[\S2.1]{CL}.
For a finite simple regular graph of positive degree let $P$ be
normalized adjacency and let $\rho(G)$ be its operator norm on the
orthogonal complement of the constants. Define
\[
 L_d=\lim_{\varepsilon\downarrow0}\sup_{\rho(G)\le\varepsilon} L_d(G)
 \qquad(d=1,2,\ldots,\infty,\mathrm P).
\]

\begin{theorem}[Sharp limit]\label{th:main}
One has $L_\infty=L_{\rm P}=1/\sqrt2$. In fact, along \emph{every}
sequence with $\rho(G)\to0$ and girth tending to infinity,
both $L_\infty(G)$ and $L_{\rm P}(G)$ tend to $1/\sqrt2$.
One compact CAT(0) target suffices for all such sequences simultaneously.
\end{theorem}

\begin{theorem}[Dimension]\label{th:dim}
One has $L_1=1/2$. For every $d\ge2$,
\begin{equation}\label{eq:bounds}
 \max\left\{1-\frac{\sqrt{2+2/d}}4,\ 
       \sqrt{\frac{\sqrt d}{2(\sqrt d+1)}}\right\}
       \le L_d<\sqrt{\frac d{2(d+1)}} .
\end{equation}
In dimension two we also have
\[
 L_2\ge\xi,\qquad
 64\xi^2(1-\xi)^2\big(1-4(1-\xi)^2\big)=1,
 \qquad 0.56990324<\xi<0.56990325 .
\]
\end{theorem}

The distinction between the supremum and a pointwise limit matters.
We have $L_d\to1/\sqrt2$ by \eqref{eq:bounds} even though we fix $d$ before sending $\rho$ to zero.
On complete graphs, uniform sampling gives $L(G,\dd)\le n/(2n-2)$,
and balanced cuts give a limiting value of $1/2$. The high-girth
sequences in Theorem~\ref{th:main} behave differently even though in
both examples $\rho(G)\to0$.
One may also allow arbitrary symmetric edge laws and require only
vanishing discrepancy on rectangles. Section~\ref{sec:weighted}
shows that this leaves every $L_d$ unchanged.

\subsection{Why these constants?}
Tomar's geometric relaxation is $\kappa(G)=|E(G)|L_\infty(G)$
\cite[Proposition 8.4]{Tomar}. Two sufficient estimates proposed in
\cite[Remark 8.19 and \S10.2, pp.~57--58]{Tomar} are $\kappa(G)\le\mathrm{SDP}(G)$ and the weaker expander
estimate $L_\infty(G)\le1/2+O(\rho(G))$. Here the maximum-cut semidefinite
program averages $(1-\ip{z_i}{z_j})/2$ over edges for real unit vectors
$z_i$, then multiplies by $|E(G)|$. Its normalized value is at most
$(1+\rho(G))/2$ by the spectral bound applied coordinatewise.
Both geometric estimates fail already in dimension two. Indeed,
Theorem~\ref{th:dim} gives graphs with $\rho\to0$ and ratios above
$0.5699$, while the normalized SDP tends to $1/2$. For the SDP
estimate Section~\ref{sec:example} gives a two-dimensional version
of the 27-vertex counterexample from \cite{Energy}.
Zhou's question
\cite[Problem 8.1, p.~147]{Zhou} restricts the tables to prices from
actual spectral points. Our examples give no such prices.
For a separate obstruction to realizing a CAT(0) metric by prices,
see \cite[Theorem 1]{Korten}.
We isolate the extra assumptions needed for the spectral discussion
in Section~\ref{sec:spectral}.

The usual nonlinear Poincar\'e problem bounds the independent-pair mean
of \emph{squared} distances by a multiple of the edge mean.
For example, Wang and Wu \cite[Theorem 1.1, p.~4]{WW} construct a
Hadamard space where this multiple must grow on bounded-degree graphs.
Here we maximize the edge mean of distances, and the denominator may
choose \emph{any} probability measure.

\subsection{The construction}
Let the girth of a forest be infinity, and set the graph distance between
components to infinity. The following realization is the main lower-bound tool.

\begin{theorem}[Signed path products]\label{th:pathproducts}
For $0<r<1$ there are integers $g,L$ and a number $\delta>0$, depending
only on $r$, with the following property. Let $G$ be a finite simple graph
of girth at least $g$, and assign any real number $u_e\in[-r,r]$ to each edge.
Set $K_{ii}=1$. For $1\le\dist_G(i,j)\le L$, let $K_{ij}$ be the product
of the $u_e$ along the unique shortest path. At greater distances, including
infinity, choose arbitrary symmetric entries $|K_{ij}|\le\delta$.
Then a single complete polyhedral CAT(0) cone $X$ contains points $x_i$ with
\begin{equation}\label{eq:products}
 \dd(x_i,x_j)^2=2(1-K_{ij}),\qquad
 \dim X\le 1+\left\lfloor\left(\frac{1+r}{1-r}\right)^2\right\rfloor .
\end{equation}
One can take $\delta\ge r^{L+1}$. In particular products on arbitrary chosen
shortest paths (one per unordered pair), with any selection of the distant entries set to zero,
are allowed.
\end{theorem}

The exclusion of $r=1$ is necessary. On an arbitrarily long odd cycle
with all parameters $-1$, every two-step distance would vanish and every
edge would have length two.

Signed shortest-path products have a precise precedent in the local
embedding method of Charikar, Makarychev and Makarychev
\cite[\S5, pp.~8--9, Corollary 5.1 and Theorem 5.2]{CMM}.
They use signed decay and obtain spherical realizations on small subsets
with a correction to the distances under path-decomposability hypotheses.
We need exact distances simultaneously on the whole graph. For example,
take a regular graph with normalized adjacency $P$ and all edge
parameters $u<-\rho(G)$. A positive semidefinite $K$ would imply
\[
   nu=\tr(PK)\ \ge\ -\rho(G)\tr K=-n\rho(G).
\]
Now take two disjoint copies, with zero correlations between them.
The resulting $K$ has a negative two-plane.
Subtracting any $c^2J$, where $J=\ind\ind^\top$, preserves this plane's
negativity, impossible for a Gram matrix of Lorentzian index one.
The negative plane also meets $\ind^\perp$ nontrivially, ruling out a
Euclidean realization of the doubled distance table by the squared-distance
identity on zero-sum coefficients.

Our starting point is the polar of a hyperbolic convex polyhedral set
studied by Charney and Davis \cite{CD}. We compress feasibility and support
minimization to bounded sets of active constraints. A comparison in all links
then controls the changes of direction of a local geodesic.
Faces can approach degeneracy as the edge parameters vary. To bound the
number of labels along a short geodesic uniformly, we normalize its spatial
part and use a one-variable convexity estimate for its time coordinate.

Section~\ref{sec:signs} gives rates in the girth and relates this construction
to local cut tests. For the truncated products in Theorem~\ref{th:signs}, one
bounded-dimensional cone realizes the whole table. On every set of up to
$\exp(a g)$ sites its squared distances are four times the separation
probabilities of random cuts. These local laws need not be consistent. Here $g$ is a
girth lower bound and $a>0$ depends on the chosen edge parameter bound.

\para{How the proofs fit together.}
Section~\ref{sec:mixing} proves the general upper bound with two
independent edges. It also deduces sharpness from Theorem~\ref{th:pathproducts},
proved in Sections~\ref{sec:polar}--\ref{sec:kernels}.
The strict upper bound in fixed dimension has a separate proof
in Sections~\ref{sec:matching}--\ref{sec:chains}. It uses the
normalization $C=2$, so a typical independent distance is close to
one at a putative extremum. Only Section~\ref{sec:spectral}
requires assumptions on tensor prices.

\section{A two-dimensional test using quadrangles}\label{sec:example}
A finite obstruction already occurs on the Schl\"afli graph. The graph,
the two-distance table and its energy estimate come from the companion
work on near-bipartite graphs \cite{Energy}, where a cube complex realizes
the table. We give a two-dimensional realization and characterize when
the same construction beats the SDP on a generalized quadrangle. The
high-girth construction below is independent of this example.

Recall that a generalized quadrangle of order $(s,t)$ has $s+1$ points
on each line and $t+1$ lines through each point. Two points are on at
most one common line. Given a point off a line, exactly one point of the
line is collinear with it. An \emph{ovoid} meets each line exactly once.

\begin{prop}\label{prop:small}
Take a finite generalized quadrangle of order $(s,t)$ with $s,t\ge2$.
Join \emph{noncollinear} points to form $G$. Give each incidence length
$\pi/4$ and put the points at radius one in the Euclidean cone over the
incidence graph. This cone is CAT(0) of dimension two. For its table,
\[
 L(G,\dd)>\frac{\mathrm{SDP}(G)}{|E(G)|}
 \quad\Longleftrightarrow\quad t\ge3\ \text{and there is no ovoid}.
\]
In particular the Schl\"afli graph on $27$ vertices gives
\[
 L(G,\dd)\ \ge\ \frac{72}{120+5\sqrt2}\ >\ \frac9{16}
                      \ =\ \frac{\mathrm{SDP}(G)}{|E(G)|}.
\]
\end{prop}

\begin{proof}
The incidence graph has no circuits of four or six edges, by the two
uniqueness axioms. Every circuit has length at least $2\pi$, so this
metric graph is CAT(1). The cone theorem gives the curvature claim.
Distinct point vertices are two steps apart if collinear and four
otherwise. Thus the distances are $\sqrt2$ on nonedges and $2$ on edges.

Put $M=st+1$. The collinearity graph has degree $s(t+1)$ and common
neighbor counts $s-1$ for adjacent pairs and $t+1$ for nonadjacent
pairs. Counting two-step paths to nonneighbors gives $s^2t$ such
nonneighbors per point. Thus $n=(s+1)M$ and $G$ has degree $k=s^2t$.
The adjacency matrix $B$ of the collinearity graph satisfies
\[
 B^2=(s-1)(t+1)I+(s-t-2)B+(t+1)J ,
\]
where $J$ is all ones. Hence $A=J-I-B$ has eigenvalues in $\{-s,t\}$
off the constants. Since $\tr A=0$, the multiplicity of $t$ is
$[s(n-1)-k]/(s+t)=s^2M/(s+t)>0$.
The spectral SDP bound $(1+s/k)/2$ is exact. Indeed
$tI-A+(k-t)J/n$ is positive semidefinite with constant positive diagonal
and range in the $-s$ eigenspace. Divide by its diagonal entry to get
an attaining Gram matrix. The normalized SDP is therefore
$[2(1-1/M)]^{-1}$.

Write $\omega$ for the clique number of $G$. Counting incidences gives
$(t+1)M$ lines. Each clique meets every line at most once, so
$\omega\le M$ with equality precisely when there is an ovoid.
For a probability vector $\lambda$ put $x=\sum_i\lambda_i^2$ and
$p=\lambda^\top A\lambda$. Then
\[
 p\le \min\{1-1/M+t(x-1/M),\ 1-1/\omega\}.
\]
The first estimate follows by subtracting the uniform vector. The second
is Motzkin--Straus \cite[Theorem 1, p.~533]{MS}. To see it, merge
any two nonadjacent support points onto the better one.
The objective is affine in their mass split. Iterate to a clique and
apply Cauchy--Schwarz.

The mean distance is $\sqrt2(1-x)+(2-\sqrt2)p$. For $t\ge3$ its upper
envelope from these two lines increases up to their intersection and
decreases afterwards. Its maximum is
\[
 2(1-1/M)-\left(2-\sqrt2-\frac{\sqrt2}{t}\right)
                     \left(\frac1\omega-\frac1M\right).
\]
An ovoid attains the first term by uniform sampling. For $t=2$ the
first affine bound on the mean already decreases in $x$ and is exact
at the uniform law on all points, where $x=1/n<1/M$. Its value there
exceeds $2(1-1/M)$. Since $L$ is the reciprocal of the largest mean
distance, this proves the criterion.

\para{The small example.}
For $(s,t)=(2,4)$ the graph is the Schl\"afli graph \cite{Schlafli}.
Here are the full incidence data. Use $a_i,b_i$ for $1\le i\le6$ and
$c_S$ for the fifteen two-element subsets of $\{1,\ldots,6\}$. The lines are
\[
 \{a_i,b_j,c_{\{i,j\}}\}\quad(i\ne j),\qquad
 \{c_S,c_T,c_U\}\quad(S,T,U\text{ partition the six indices}).
\]
Each point lies on five lines, and a collinear pair determines its
line. No outside point is collinear with two points of one line,
as one sees directly from the two types. The three points on a line
therefore have $3\cdot8=24$ distinct neighbors off it, as required.

The six $a_i$ form a clique in $G$. In any clique the selected index
pairs must intersect, so form a star or a triangle if nonempty.
Only unused indices can occur on letter vertices. With $j$ unused
indices the letter part has size at most $\max(j,2)$ if $j>0$ and is
empty otherwise. This gives $\omega=6$. Substituting $t=4$, $M=9$
in the envelope proves the stated bound.
\end{proof}

This also gives an infinite family. The classical elliptic quadrangles
$Q(5,q)$ have order $(q,q^2)$ for every prime power $q$, with no ovoid
\cite[3.1.1(i), p.~25 and 3.4.1(ii), p.~36]{PT}. Their graphs have
$\rho=1/q^2$. Their advantage over SDP tends to zero, since even
sampling the uniform law gives mean distance at least $2k/n\to2$.
The next construction gives a gap bounded away from zero.

\section{Two edges and a sampling test}\label{sec:mixing}
Let $(I,I')$ be a uniform oriented edge and $(J,J')$ an independent
copy. Write $m=\E\dd(I,J)$, $\ell=\E\dd(I,I')$ and $C=C(\dd)$.
Testing the uniform measure and then equal masses on two points gives
$m\le C/2$ and $0\le\dd_{ij}\le C$.
Ptolemy's inequality, valid in every CAT(0) space \cite[Theorem 1.3]{FLS},
and reversal of the second edge give
\[
 \ell^2\le 2\E\dd(I,J)\dd(I',J')
       =2\ip{\dd}{(P\otimes P)\dd}.
\]
Here the inner product uses uniform probability on ordered vertex pairs.
The eigenvalues of $P\otimes P$ off constants have absolute value at most
$\rho=\rho(G)$, so
\begin{equation}\label{eq:ptolemy}
 \ell^2\le2\big((1-\rho)m^2+\rho\E\dd(I,J)^2\big)
          \le2\big((1-\rho)m^2+\rho Cm\big)\le(1+\rho)C^2/2 .
\end{equation}
The first inequality needs no bound on $C$. The last proves the
upper half of Theorem~\ref{th:main}.

\subsection{A finite bound without a mixing error}
There is more information in Ptolemy if the two edges are tested against
a weight. Here is the finite version, also valid for any finite reversible
Markov chain with stationary probability $\mu$. Use stationary one-step
pairs for edges and independent $\mu$-samples for independent vertices.
Ignore sites of zero stationary mass. Take $0\le\rho\le1$ to be
the $L^2(\mu)$ operator norm of $P$ off constants.

\begin{theorem}[Variance loss]\label{th:defect}
Suppose $\dd$ is Ptolemaic with $C(\dd)\le1$ and $\rho\le1/3$.
Put $v=\operatorname{Var}(\dd(I,J))$. Then
\begin{equation}\label{eq:defect}
   \ell^2+(1-3\rho)v+\tfrac{\rho}{3}v^2 +m(1-2m)^2\le \tfrac12 .
\end{equation}
In particular $\ell^2+v^2/9\le1/2$, so every nonconstant table on the support of $\mu$
has $\ell<1/\sqrt2$.
\end{theorem}

\begin{proof}
Write $(x,y),(z,w)$ for independent stationary edges.
The nonnegative function $a(x)=\E[\dd(x,y)\mid x]$ has mean $\ell$.
The key use of the maximum in $C$ is to sample with density $a/\ell$.
Writing $D=\dd(x,z)$ gives
\[
    \E D\dd(x,y)\dd(z,w)=\E D a(x)a(z)\le\ell^2/2,
\]
also true for $\ell=0$. Multiply Ptolemy by $1-D\ge0$ to obtain
\begin{equation}\label{eq:weightedPt}
   \ell^2/2\le
       \underbrace{\E (D-D^2)\dd(y,w)}_{U}
       +\underbrace{\E (1-D)\dd(x,w)\dd(y,z)}_{V}.
\end{equation}

Let $H=\dd-m$, $v=\E H(x,z)^2$ and $g(x)=\E_z H(x,z)$, $s^2=\E g(x)^2$.
On independent pairs write $P_1,P_2$ for the action of $P$ on each
coordinate. The functions $g(x),g(z)$ and $H-g(x)-g(z)$ are orthogonal.
The last has zero conditional means. In particular $2s^2\le v$ and
\[
   \norm{P_1P_2H}_2^2\le
   \rho^2\big(2s^2+\rho^2(v-2s^2)\big)
       \le\frac{\rho^2}{9}(v+16s^2).
\]
Here each application on a centered coordinate contracts by $\rho$.
Also $|(D-D^2)-(m-m^2)|\le(1-m)|D-m|$ since $m\le1/2$.
For $U$ subtract the \emph{mean} $m-m^2-v$ of $D-D^2$ against
$P_1P_2 H$. The shift by $v$ matters at $\rho=1/3$, since
\[
  \operatorname{Var}(D-D^2)\le(1-m)^2v-v^2 .
\]
By Cauchy--Schwarz and then the arithmetic--geometric mean inequality,
\begin{align*}
 U&\le m^2(1-m)-mv+\tfrac\rho3
              \sqrt{\big((1-m)^2v-v^2\big)(v+16s^2)}\\
  &\le m^2(1-m)-mv+\tfrac\rho3
                         \big[(1-m)(v+8s^2)-v^2/2\big] .
\end{align*}
Indeed split the product under the square root using the factors
\[
             (1-m)v-\frac{v^2}{1-m},\qquad (1-m)(v+16s^2).
\]
For $V$, condition on $x,z$ to replace the last two factors by
$m+P_2H$ and $m+P_1H$ respectively. Using
$(1-D)ab\le(a^2+b^2)/2$ on their quadratic term and symmetry gives
\begin{align*}
 V&\le m^2(1-m)-2m\ip H{P_2H}+\norm{P_2H}_2^2\\
  &\le m^2(1-m)+(1-2m)s^2+\rho(2m+1/3)(v-s^2).
\end{align*}
Indeed $P_2$ fixes $g(x)$ and
$\norm{P_2(H-g(x))}_2\le\rho\norm{H-g(x)}_2$.

Combining the estimates gives
\[
 \ell^2+(1-3\rho)v+\tfrac\rho3 v^2\le4m^2(1-m)+(1-2m)
 \left[(1-5\rho/3)v+2(1+7\rho/3)s^2\right].
\]
The bracket is at most $1/2$. If $m\le1/3$, then $v\le m(1-m)\le2/9$
and $2s^2\le v$, giving at most $40/81$. Otherwise test the probability
density $1+2g\ge0$ in $C$. Its energy is
\[
 m+4s^2+4\E (D-1/2)g(x)g(z)\ \ge\ m+2s^2,
\]
since $|D-1/2|\le1/2$. Thus $s^2\le1/12$, and with $v\le1/4$ the
bracket is at most $5/12$. Finally
$4m^2(1-m)+(1-2m)/2=1/2-m(1-2m)^2$.
For $0\le v\le1/4$ the loss $(1-3\rho)v+\rho v^2/3$ decreases
with $\rho$, so is at least $v^2/9$ throughout the range.
A nonconstant distance table has positive variance since the diagonal
has positive probability.
\end{proof}

\begin{lemma}[Edge concentration]\label{lem:saturation}
For a finite reversible walk suppose $0\le\dd\le1$, $m\le1/2$
and Ptolemy's inequality holds. Put $\delta=1/2-\ell^2$. Then
\begin{equation}\label{eq:concentrate}
          \E|\ell\dd(I,I')-1/2|\le\delta+6\sqrt v .
\end{equation}
On any sequence satisfying Theorem~\ref{th:defect}'s hypotheses
with $\ell\to1/\sqrt2$, one has $\dd(I,I')\to1/\sqrt2$ and
$\dd(I,J)\to1/2$ in $L^2$.
\end{lemma}
\begin{proof}
For fixed $x,y$ apply Ptolemy against a stationary edge. Using
$2ab\le a^2+b^2$ on each product gives
\[
       \ell\dd(x,y)\le b(x)+b(y),\qquad
       b(x)=\E_J\dd(x,J)^2 .
\]
Since $m\le1/2$, $\E(b(I)-1/4)_+\le\E|\dd(I,J)^2-m^2|\le(3/2)\sqrt v$.
For $W=\ell\dd(I,I')-1/2$ we get
$\E|W|=2\E W_++\delta\le4\E(b(I)-1/4)_++\delta$ for either sign of $\delta$.
For the final assertion use $v^2\le9\delta$ and
$\ell^2\le 2(m^2+\rho v)$ from \eqref{eq:ptolemy}
(the same product-walk proof holds for reversible chains). All
variables are bounded.
\end{proof}

\subsection{Stability at the endpoint}
The coefficient of $v$ in \eqref{eq:defect} vanishes at $1/3$.
The triangle inequality on very short pairs prevents this loss from
being sharp.

\begin{prop}\label{prop:endpoint}
Put $c=10^{-8}$. For every finite reversible walk with $\rho\le1/3+c$
and every Ptolemaic pseudometric with $C\le1$,
\[
                         \ell^2+c v\le 1/2 .
\]
\end{prop}
\begin{proof}
Write $R=1/3+c$, $B=P_2H$ and $\delta=1/2-\ell^2$.
We retain two nonnegative errors from the estimate for $V$:
\[
       X=\ip HB-s^2+R(v-s^2),\qquad Y=\E D B^2 .
\]
Indeed $B=g(x)+P_2(H-g(x))$ and the second summand has norm at
most $R\sqrt{v-s^2}$, so $X\ge0$. Keeping the factor $1-D$ in the
quadratic term gives
\begin{align*}
 V&\le m^2(1-m)-2m\ip HB+\|B\|_2^2-Y\\
  &\le m^2(1-m)+(1-2m)s^2+(2mR+R^2)(v-s^2)-2mX-Y .
\end{align*}
The coefficient $2mR+R^2$ exceeds its value at $R=1/3$ by at most $2c$.
In the estimate for $U$, replacing $1/3$ by $R$ costs at most $cv$.
In fact the bound on $\|P_1P_2 H\|_2$ is the Euclidean norm of
$(R\sqrt{2s^2},R^2\sqrt{v-2s^2})$. This vector moves by at most
$c\sqrt v$ and the other factor in Cauchy--Schwarz is at most $\sqrt v$.
Dropping $m(1-2m)^2$ in the calculation at $1/3$ gives
\begin{equation}\label{eq:endslack}
 \delta+6cv\ \ge\ v^2/9+(1-2m)(1/2-J)+4mX+2Y,\qquad
 J=\tfrac49v+\tfrac{32}9s^2 .
\end{equation}
Suppose $\delta<cv$. Since $J\le40/81$ as before,
$0\le v^2/9<7cv$, hence $0<v<63c$.
Now $J\le20v/9<1/4$, so $1-2m<28cv$, $m>0.49$ and
$s^2\le(1-2m)/4<7cv$ by the density $1+2g$. Also $X,Y<4cv$ and
$\ell^2\le1/2+6cv<0.708^2$. By orthogonality and the definition of $X$,
\[
 Z=\|B+RH\|_2^2\le(1+R)^2s^2+2RX<20cv,\qquad
 \E D H^2\le2(Z+Y)/R^2<432cv .
\]
Thus almost all the variance is on very short pairs.

Specifically, call $(x,z)$ short if $D<1/100$. They have probability
at least $4(1-43200c)v>3v$, since $-1/2\le D-m<0$ there. For each fixed
$z$ their conditional probability is at most $3\sqrt v$. Indeed two
points in that ball have distance at most $0.02$, so its squared mass
times $(m-0.02)^2$ is at most $v$.

Recall the conditional edge mean $a(z)$ and the independent second
moment $b(z)=\E_J\dd(z,J)^2$. Since
$b(z)=m^2+2mg(z)+\E_J H(z,J)^2$, we have $\E(b-1/4)_+\le s+v$.
Condition on $z$ in Lemma~\ref{lem:saturation}'s proof and use Jensen's
inequality. Since $s<3\sqrt{cv}$ and $v<8\sqrt{cv}$,
\[
 \E|\ell a(z)-1/2|\le \delta+4(s+v)<45\sqrt{cv}.
\]
The set of $z$ with $a(z)<0.69$ has mass at most $4500\sqrt{cv}$.
Discarding them removes at most $13500\sqrt c\,v<2v$ short pairs
in probability. On the remaining short pairs the triangle inequality gives
\[
  B(x,z)+RH(x,z)\ge a(z)-0.01-(1+R)m>0.01 .
\]
Their probability exceeds $v$, forcing $Z>10^{-4}v$, a contradiction.
\end{proof}

The largest possible radius for a uniform ceiling of $1/\sqrt2$ is at
most $\sqrt2-1$. On two sites at distance one use the uniform stationary
law with probability $(1+\rho)/2$ of switching. Then $C=1$ and
$\ell=(1+\rho)/2$. The exact transition remains open here.

\subsection{Sampling small blocks}
For the converse, suppose $\dd_{ij}^2=2(1-K_{ij})$ with $K_{ii}=1$ and
every principal block on at most $h\ge2$ labels positive semidefinite.
Take $h$ independent samples $I_a$ from an arbitrary law $\lambda$.
Repeated indices preserve positive semidefiniteness. Hence
\[
 0\le\E\sum_{a,b=1}^h K_{I_aI_b}=h+h(h-1)\lambda^\top K\lambda,
 \qquad
 (\lambda^\top\dd\lambda)^2\le 2(1-\lambda^\top K\lambda)
                          \le\frac{2h}{h-1}.
\]
For fixed $r\in(0,1)$ take all edge parameters $-r$, use products on
chosen paths and zero between components. For every fixed $h$ these
blocks are positive definite at sufficiently large girth, by
Lemma~\ref{lem:blocks} below. Theorem~\ref{th:pathproducts} therefore gives
\begin{equation}\label{eq:lower}
 L_d(G)\ge\frac12\sqrt{(1+r)(1-1/h)}
 \quad\text{if}\quad d>\left(\frac{1+r}{1-r}\right)^2
\end{equation}
for all such graphs, increasing the girth threshold as necessary.

For existence, take primes $p\equiv1\bmod4$ and arbitrarily large primes
$q\equiv1\bmod 4p$. By quadratic reciprocity $(p/q)=1$. The nonbipartite
Lubotzky--Phillips--Sarnak graphs $X^{p,q}$ have degree $p+1$, girth
tending to infinity with $q$ for fixed $p$, and
$\rho\le 2\sqrt p/(p+1)$ \cite[Theorems 3.4 and 4.1]{LPS}.
Let $p$ grow, taking $q$ sufficiently large each time.
First sending $h$ to infinity and then $r$ to one proves the sharp limit
on every sequence in Theorem~\ref{th:main}. For the second lower bound in \eqref{eq:bounds}
instead let $r$ increase to $(\sqrt d-1)/(\sqrt d+1)$.

Finally enumerate the constructions just used for all finite graphs
up to isomorphism and rational $r$ in the allowed range for each graph.
This countable list suffices to take the indicated limits. Restrict each
configuration to a compact convex ball about the cone point (each cone
has finitely many cells). Rescale the balls to radii $2^{-j}$ and identify
their centers. The resulting space is compact since the radii tend to zero.
Every triangle lies in a finite subunion, which is CAT(0) by convex gluing
\cite[II.11.1]{BH}. Scaling preserves the ratios.

The same argument gives a single compact target for each $d$ realizing
all the stated lower bounds in that dimension, including the constructions
of Section~\ref{sec:lower}. The dimension stays at most $d$. Indeed, collapse all but the
first $n$ balls to the center. The resulting continuous retractions
converge uniformly to the identity. Pulling back arbitrarily fine open
covers of the finite polyhedral unions gives covers of arbitrarily small
mesh and multiplicity at most $d+1$ on the compact target.

\section{From local slabs to a spherical complex}\label{sec:polar}
We state a local criterion with a closure operation. A small collection of marked sites may require some intermediate sites
in order to bound how many constraints can be tight. A closure on a finite
set $V$ is an extensive, monotone, idempotent operation $W\mapsto\cl W$
on subsets, with $\cl\varnothing=\varnothing$. Model sizes below count
\emph{generators} $|W|$, even if $\cl W$ is much larger.

\begin{theorem}[Local polar criterion]\label{th:polar}
Fix an integer $D\ge2$, $0<\lambda\le1$ and $\eps>0$. There is an integer
$N=N(D,\lambda,\eps)$ with the following property. Let $K$ be symmetric
on a finite set $V$ with a closure, with $K_{ii}\le1$ and equality on
a distinguished set $V_0\subseteq V$ (possibly all of $V$). Suppose
\begin{enumerate}
\item $K_{\cl W}$ is positive definite for $|W|\le N$, and
$K_S\ge\lambda I$ for $|S|\le D$.
\item For some open interval of $c\in(0,1)$, the following hold throughout
the interval. In every model generated by $|W|\le N$, take vectors
$v_i$, $i\in\cl W$, of Gram matrix $K_{\cl W}$. Whenever
\[
    |x|\le1,\qquad |v_i\cdot x|\le c\quad(i\in\cl W),
\]
at most $D$ sites satisfy $|v_i\cdot x|\ge c-\eps$.
\item For all $c$ in the same interval, distinct $i,j\in V_0$ and all $k\in V$,
\begin{equation}\label{eq:triple}
   2c^2<1+K_{ij},\qquad |K_{ik}+K_{jk}|\le1+K_{ij}.
\end{equation}
\end{enumerate}
Then there are points $x_i$ in one complete polyhedral CAT(0) cone of
dimension at most $D$ with $\dd(x_i,x_j)^2=2(1-K_{ij})$ for all $i,j\in V_0$.
\end{theorem}

Unlike a uniform shape hypothesis, the eigenvalue condition here is on the
Euclidean input before any rank-one subtraction. The spherical faces
constructed below can have arbitrarily small altitudes. We take
$N\ge5D+2$ for the moment. Section~\ref{sec:gallery} gives the remaining
bound without reference to $K$ or the interval of $c$.

\subsection{Models and signs}
There are two labels $(i,s)$ over each site, $s\in\{+1,-1\}$.
In a model write $a_{(i,s)}=s v_i$ and $n_{(i,s)}=(a_{(i,s)},c)$,
with Lorentzian form
\[
                 \ip{(y,t)}{(z,u)}=y\cdot z-tu.
\]
The Euclidean part of the model is the span of its $v_i$.
Smaller models embed isometrically in larger ones when their closures
are nested, with the last coordinate fixed. Globally we work with formal
coefficients on labels. The pairings $Q_{ab}=a_{a}\cdot a_b$ and
$M_{ab}=\ip{n_a}{n_b}=Q_{ab}-c^2$ are determined by $K$ and the signs.
For a set $T$ of labels write $[T]$ for its underlying sites.
We never require the entire formal space to be Lorentzian.

Choose $c$ in the given interval so that $M_T$ is nonsingular whenever
$T$ has at most $D$ labels over distinct sites. Indeed, $Q_T$ is positive
definite, and each such nonempty $T$ excludes only the value satisfying
$c^2\ind^\top Q_T^{-1}\ind=1$. No uniform separation from these values
is needed.

Use the hyperbolic model of future unit timelike vectors, those of square
$-1$ and positive last coordinate. Our polyhedron is given in ball coordinates by
\[
 X=\frac{(x,1)}{\sqrt{1-|x|^2}},\qquad
 |x|<1,\qquad a_b\cdot x\le c\quad\text{for all labels }b
                       \text{ over }\cl W.
\]
A label is active at equality, equivalently $\ip{X}{n_b}=0$.
Call $F$ feasible in the model if all labels in $F$ can be active together.

At a point of the closed unit ball satisfying the slabs, the full active set
$T$ has at most $D$ labels over distinct sites. Moreover $M_T\ge0$ since
$(x\cdot\sum t_b a_b)^2=c^2(\sum t_b)^2\le|\sum t_ba_b|^2$.
Our choice makes $M_T$ positive definite. Thus the minimum-norm solution
$x_T$ to the active equations satisfies
\begin{equation}\label{eq:xT}
  x_T=c\sum_{b\in T}(Q_T^{-1}\ind)_b a_b,\qquad
  |x_T|^2=c^2\ind^\top Q_T^{-1}\ind<1
\end{equation}
by the rank-one test. For $T=\varnothing$ use $x_T=0$.
From a boundary witness a small step towards $x_T$ enters the open ball
and respects all constraints. In particular closed and open feasibility
agree. At an interior witness we can also make every active label outside
$F$ strict, while preserving $F$, by independence of the active Euclidean
normals.

\para{Why test feasibility?}
Charney and Davis's correction \cite[p.~619 of the correction]{CD}
requires a face meeting the future hyperboloid. Even in our ball model,
testing $M_F>0$ alone can give the wrong answer.
Take orthonormal $e_0,\ldots,e_6$, a root $v_0=e_0$, four leaves
$v_i=(e_0+\sqrt3 e_i)/2$ and two isolates $v_5=e_5,v_6=e_6$.
Prescribe equality on the positive labels of the leaves and isolates. At
$v_0\cdot x=ct$ the least possible squared norm is
\[
       c^2\big[t^2+\tfrac{16}3(1-t/2)^2+2\big].
\]
At $c^2=29/125$ its unconstrained minimum is $174/175<1$,
so $M_F>0$. With $|t|\le1$ it is $377/375>1$ (Figure~\ref{fig:star}).
Conversely as $c^2$ tends up to $3/13$ from below, the seven positive
labels are feasible together while their shifted Gram matrix tends to
a singular one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small, line cap=round,line join=round]
\begin{scope}
\node[anchor=west,text=slate,font=\footnotesize\sffamily] at (-.2,3.48) {SIX PRESCRIBED EQUALITIES};
\foreach \x/\y in {0/0.60,0/2.60,2.10/0.60,2.10/2.60}{
   \draw[slate,line width=.6pt] (1.05,1.60)--(\x,\y);
}
\foreach \x/\y in {0/.60,0/2.60,2.10/.60,2.10/2.60,3.45/.60,3.45/2.60}{
   \filldraw[fill=fog,draw=heading,line width=.85pt] (\x,\y) circle[radius=7pt];
   \node[text=heading] at (\x,\y) {$+$};
}
\filldraw[draw=linegray,fill=white,line width=1pt] (1.05,1.60) circle[radius=7.6pt];
\node[text=linegray] at (1.05,1.60) {$0$};
\node[anchor=west,text=linegray] at (1.48,1.60) {root};
\node[anchor=north,text=slate,font=\footnotesize] at (1.05,.15) {four leaves};
\node[anchor=north,text=slate,font=\footnotesize] at (3.45,.15) {isolates};
\end{scope}
\draw[slate!28] (4.91,-.10)--(4.91,3.68);
\begin{scope}[shift={(6.40cm,0cm)}]
\node[anchor=west,text=slate,font=\footnotesize\sffamily] at (-.32,3.48) {LEAST SQUARED NORM AT ROOT VALUE $ct$};
\fill[fog] (0,.28) rectangle (1.68,2.98);
\draw[slate!48] (0,.28)--(7.0,.28);
\draw[slate,densely dashed] (0,1.14)--(7.0,1.14);
\node[left,text=slate] at (0,1.14) {$1$};
\draw[heading,line width=.7pt] (1.68,.28)--(1.68,2.98);
\begin{scope}
\clip (0,.28) rectangle (7,2.98);
\draw[linegray,line width=1.1pt,domain=0:7,samples=50] plot (\x,{.56857143+.16707819*(\x-4.25142857)^2});
\draw[heading,line width=1.15pt,domain=0:1.68,samples=15] plot (\x,{.56857143+.16707819*(\x-4.25142857)^2});
\end{scope}
\draw[linegray,densely dotted] (4.25143,.28)--(4.25143,.56857);
\fill[linegray] (4.25143,.56857) circle[radius=2.3pt];
\fill[heading] (1.68,1.67333) circle[radius=2.3pt];
\node[above right,text=heading] at (1.78,1.67) {$377/375$};
\node[anchor=east,inner sep=0pt,text=linegray] at (6.93,.55) {$174/175$};
\node[anchor=north,text=heading] at (1.68,.22) {$1$};
\node[anchor=north,text=linegray] at (4.25143,.22) {$8/7$};
\node[anchor=north] at (6.95,.22) {$t$};
\end{scope}
\end{tikzpicture}
\caption{The root slab forces $t\le1$. The unconstrained minimum below
one occurs beyond the slab. Shading shows the allowed part of the plotted interval.}
\label{fig:star}
\end{figure}

\subsection{A face test with bounded witnesses}
Declare $F$ to be a face if it lies in a set $T$ of at most $D$ labels
over distinct sites with $|x_T|<1$ and
\begin{equation}\label{eq:global}
                        a_b\cdot x_T\le c\quad\text{for every label }b.
\end{equation}
Each individual pairing in \eqref{eq:global} is defined by $Q$, in the model
on $[T]\cup[\{b\}]$. These faces form a finite simplicial complex $\mathcal P$.
A face $F$ is feasible in every model with $|W|\le N-D$ and
$[F]\subseteq\cl W$. In fact use $x_T$ in the model on $W\cup[T]$, then
project orthogonally in ball coordinates to the Euclidean space of the
model on $W$. This preserves all required pairings and does not increase
the norm.

\begin{lemma}[Compression]\label{lem:compress}
If $|F|\le D$ and $F$ is feasible in all models on $W\supseteq[F]$
with $|W|\le D+1$, then $F$ is a face.
\end{lemma}
\begin{proof}
In each such model minimize $|x|$ subject to the slabs and the equations
on $F$. The minimizer is unique and has norm less than one.
Choose a model maximizing that minimum, with minimizer $x$ and active set $T$.
Every direction orthogonal to the active normals is an admissible
two-sided variation, so $x=x_T$. This is still the unique minimizer if
we keep only the inequalities on $T$ and the equations on $F$.
Indeed a competing point of no larger norm would give, by a small step
towards it, a point of strictly smaller norm satisfying even the discarded
strict inequalities. This argument transfers to extensions by orthogonal
projection onto the span of the active normals.

Now $[T]$ generates a submodel, even if some active sites were added
by closure. For every $j\in V$ the model on $[T]\cup\{j\}$ is among those
tested. Its minimum is no larger, so uniqueness forces $x_T$ to obey the
constraints over $j$. This proves \eqref{eq:global}.
\end{proof}

Every singleton over $V_0$ is a face, using $x=c a_b$ for label $b$.
For a pair of positive labels over $i,j\in V_0$ take
$x_T=c(v_i+v_j)/(1+K_{ij})$ and apply \eqref{eq:triple}.
Every face has positive definite $M_F$. Make its simplex the positive
spherical span of its unit vertices $n_b/\sqrt{M_{bb}}$.
Auxiliary labels with no feasible singleton are simply absent.
The metrics agree on common faces. We use intrinsic length, with distance
infinite between distinct components.

\section{A distance comparison in every link}\label{sec:links}
For a face $F$ write $\link_F$ for its spherical link, taking
$\link_\varnothing=\mathcal P$. A link point $p$ is represented by
$\sum_b p_b n_b$ of square one, perpendicular to $\operatorname{span}F$,
with $p_b\ge0$ off $F$ and
\[
                  T_p=F\cup\{b\notin F:p_b>0\}
\]
a face. This is the spherical simplex obtained by projecting the
remaining normals off $\operatorname{span}F$ and taking their positive span.
The coefficients on $F$ are determined by orthogonality.
The normal link of the simplex corresponding to $T\supset F$ is
$\link_T$. These statements follow by successive orthogonal projections
in each positive definite simplex.

\begin{prop}\label{prop:link}
For distinct $p,q\in\link_F$ one has $\ip p q<1$, and
\begin{equation}\label{eq:angle}
      \ip p q>-1\quad\Longrightarrow\quad
           \dd_{\link_F}(p,q)\le\arccos\ip p q .
\end{equation}
\end{prop}
This is the local counterpart of the comparison of Moussong
and Charney--Davis \cite[Theorem 3.2.2, author copy p.~16]{CD}.
A minimizing direction found in one model must give an actual direction
of the global complex. The second compression below ensures this.

\begin{proof}
Put $S=T_p\cup T_q$ and use the model on $[S]$. A point activating $T_p$
pairs to zero with $p$ and nonpositively with $q$, with the reverse
statements at a point activating $T_q$. Every nonzero causal vector
(one of nonpositive square) pairs with all future timelike vectors with
the same strict sign. Also $p-q$ is nonzero in this model. Indeed we
recover each of $p,q$ separately from its spatial part by independence
of the $v_i$. Off $[F]$ a nonzero coefficient determines its label by its sign, and over
$[F]$ only the specified label can occur. Thus $p-q$ is spacelike,
giving $\ip p q<1$.

Write $a=\ip p q\in(-1,1)$ and $u=(q-ap)/\sqrt{1-a^2}$.
We seek a unit vector $z$ perpendicular to $p$ and $\operatorname{span}F$
whose support together with $T=T_p$ is a face, with
\begin{equation}\label{eq:descent}
             z_b\ge0\quad (b\notin T),\qquad \ip u z\ge1.
\end{equation}
Then $p'=(\cos t)p+(\sin t)z$ lies in $\link_F$ for small positive $t$,
and $\ip{p'}q\ge\cos(\arccos a-t)$.

In any model on $W\supseteq[S]$ with $|W|\le3D+1$ minimize
$-\ip u X$ on the hyperbolic face activating $T$. This face is nonempty.
The function is nonnegative since $\ip p X=0$ and $\ip q X\le0$.
If a minimizing sequence approaches the unit sphere in ball coordinates,
boundedness forces the numerator $-\ip u{(x,1)}$ to vanish at a limit.
Every coefficient of $q$ on $T_q\setminus F$ is positive, so the limit
activates all of $S$. Closed feasibility gives an interior witness with
value zero. Otherwise compactness gives a minimizer directly.
The minimum is zero precisely when $S$ is feasible in the model.

Suppose the minimum $f$ is positive, attained at $X$ with full active
set $R\supseteq T$. The tangent projection $z_0=u-fX$ lies in the span
of the active normals with nonnegative coefficients on $R\setminus T$.
Indeed, at $X$ every tangent vector $y$ pairing to zero on $T$ and
nonpositively on $R\setminus T$ is an admissible forward variation,
by normalizing $X+t y$ back to the hyperboloid. Thus
$\ip{z_0}y=\ip u y\le0$. In the Euclidean tangent space the active
normals are independent. Test first vectors perpendicular to all of them,
then vectors with one negative pairing on $R\setminus T$ and all other
pairings zero. This proves the assertion.

The point $X=(u-z_0)/f$ is supported on the model generated by
$B=[S\cup R]$, with $|B|\le3D$. It remains the unique minimizer there.
More generally in any model containing $B$, for a feasible $X'$ activating $T$,
\begin{equation}\label{eq:reverse}
       \ip u{X'}=\ip{z_0}{X'}+f\ip X{X'}\le-f ,
\end{equation}
with equality possible only at $X'=X$, by the reverse Cauchy inequality
on the future unit hyperboloid. Here $X$ need not be feasible in the
larger model for the comparison to apply.

Choose the largest minimum over models on $W\supseteq[S]$ with
$|W|\le3D$. If it is zero then $S$ is feasible in its own model,
so $|S|\le D$. Since $D+1\le3D$, Lemma~\ref{lem:compress} makes $S$ a face. Take $z=u$.
Otherwise compress as above. If $X$ violated any extra constraint over
$j\in V$, the model on $B\cup\{j\}$ would have a strictly larger minimum
by attainment and \eqref{eq:reverse}. Recompressing this positive minimum
to at most $3D$ generators contradicts maximality. Thus $X$ obeys every
extra constraint, each pairing determined in the relevant extension of
$B$. For a model on $W\supseteq[R]$ of size at most $D+1$, realize $X$
in the model on $B\cup W$ and project in ball coordinates to $W$.
Lemma~\ref{lem:compress} shows that $R$ is a face.
As $\ip{z_0}{z_0}=\ip u{z_0}=1+f^2$, the vector
$z=z_0/\sqrt{1+f^2}$ has all properties in \eqref{eq:descent}.
Orthogonality follows because $X$ activates $T$.

Finally fix $q$ and an initial $p_0$ with $\ip{p_0}q>-1$.
On the compact part of its link component where $\ip p q\ge\ip{p_0}q$
put $b(p)=\arccos\ip p q$. Minimize $b$ subject to
$\dd_{\link_F}(p_0,p)+b(p)\le b(p_0)$. The set is nonempty and compact,
as the complex is finite. At any minimizer other than $q$ the small arc
above moves a distance at most $t$ and decreases $b$ by at least $t$.
Hence the minimizer is $q$, proving \eqref{eq:angle}.
\end{proof}

\section{How many labels can a short geodesic use?}\label{sec:gallery}
For fixed finitely many shapes, length bounds on galleries are classical
(see \cite[p.~11]{McC}). Here even the shapes can vary. We bound the
number of distinct labels used with positive coefficient. This suffices
to place an entire short curve in one model.

\subsection{Direction changes before localization}
We recall the elementary angle test
\cite[\S1.5 and Lemma 3.3.1]{CD}. Locally at a point in the relative
interior of a simplex, the space of directions is the spherical join of
the tangent unit sphere of the simplex with its normal link.
A local geodesic is made of great-circle segments. At a break the two
outward directions have link distance at least $\pi$. Equivalently their
tangential parts are opposite, their normal parts have equal length
and, if nonzero, the unit normal directions are at distance at least
$\pi$ in the normal link. This follows from the spherical join formula
with angles truncated at $\pi$. The test is also sufficient.
There are finitely many segments on a compact parameter interval in
each finite complex. In a small spherical cone neighborhood about
a point of the path, either side of the path from that point is radial.
Use a finite subcover. We do not use a uniform bound here.

Consider a unit-speed local geodesic $p(t)$ in $\link_F$. At a break
whose minimal simplex corresponds to $T\supset F$, place the two incident
simplices in the model generated by their sites. The tangent jump
$p'(t+)-p'(t-)$ is the sum of the two outward velocities.
If their normal length is positive, write the unit normal parts as
$w_1,w_2\in\link_T$. By Proposition~\ref{prop:link},
$\ip{w_1}{w_2}\le-1$. Thus $w_1+w_2$ is causal. A hyperbolic point
activating exactly $T$ in this model pairs strictly negatively with
both, so their sum points to the future. If the normal length is zero,
the jump is zero. The time coordinate $q(t)=c\sum_b p_b(t)$ satisfies
\begin{equation}\label{eq:time}
       q''+q=0\ \text{on segments},
       \qquad q'(t+)\ge q'(t-)\ \text{at breaks}.
\end{equation}
All pairings in this step use at most $2D$ sites as generators.
The same calculation applies in every iterated link.

\subsection{A variation estimate}
\begin{lemma}\label{lem:variation}
On a geodesic as above of length at most $2\pi$, put
$b_i(t)=p_i(t)/\sqrt{1+q(t)^2}$ for each label $i$, extending by zero
off its support. There is a common nonnegative integrable function
dominating $|b_i'|$ almost everywhere for every $i$, with integral at most
$50/\sqrt\lambda$.
\end{lemma}
\begin{proof}
On a smooth piece write $p=(v,q)$. Then
$|v|^2=1+q^2$, $|v'|^2=1+(q')^2$ and $v\cdot v'=qq'$.
Consequently
\begin{equation}\label{eq:speed}
 \left|\left(\frac v{\sqrt{1+q^2}}\right)'\right|^2
    =\frac1{1+q^2}+\frac{(q')^2}{(1+q^2)^2}.
\end{equation}
The Euclidean Gram bound on the signed sites in the simplex therefore gives
$|b_i'|\le(1+|(\arctan q)'|)/\sqrt\lambda$.
The coefficient functions are continuous and piecewise smooth.

Split the parameter interval into at most four intervals of length at most
$\pi/2$. On each, measure $t$ from its midpoint and put
\[
                       y=\tan t,\qquad h(y)=q(t)/\cos t.
\]
By \eqref{eq:time}, $h$ is piecewise affine with nondecreasing slopes:
$dh/dy=q'\cos t+q\sin t$. Hence $\arctan h$ has total variation at most
$2\pi$, since $h$ decreases and then increases, allowing either part to
be absent. From $q=h\cos t$ and $\cos t\ge1/\sqrt2$ we obtain
\[
            |(\arctan q)'|
          \le\sqrt2\,|(\arctan h)'|+\tfrac12|\tan t|
\]
with derivatives in $t$. Summing these estimates over at most four intervals bounds
the integral by \mbox{$3\pi+8\sqrt2\pi<50$} before division by $\sqrt\lambda$.
\end{proof}

\begin{lemma}[Uniform localization]\label{lem:gallery}
There is an integer $B=B(D,\lambda,\eps)$ such that a local geodesic
of length at most $2\pi$ in any $\link_F$ uses at most $B$ labels,
including $F$.
\end{lemma}
\begin{proof}
Put $\eta=\min(1/4,\eps^2/4)$ and $\Delta_F=1-|x_F|^2$.
If $\Delta_F\le\eta$, there are at most $D$ distinct sites over which a label can
extend $F$ to a face of size $|F|+1$. Indeed put $D+1$ proposed extensions
over distinct sites
and $F$ in one model. Each extension has a witness there within
$\sqrt{\Delta_F}$ of $x_F$, by orthogonality to the minimum-norm solution
of the equations on $F$. Any one of these witnesses is then within
$\eps$ of every other. All $D+1$ sites would be nearly active at the first witness,
contrary to the hypothesis. Thus there are at most $2D$ extension labels.

Now let $\Delta_F>\eta$. By \eqref{eq:xT} and Cauchy--Schwarz,
$M_F\ge\Delta_F Q_F\ge\eta\lambda I$ for nonempty $F$.
At any point on the curve write $b_{\rm out}$ for the coefficients of
Lemma~\ref{lem:variation} outside $F$. They are nonnegative. Since
$M_F b_F=-M_{F,{\rm out}}b_{\rm out}$ and $|M_{ij}|\le2$,
\[
  \norm{b_F}_1\le\frac{2D}{\eta\lambda}\norm{b_{\rm out}}_1,\qquad
  1=\left|\sum b_i a_i\right|\le\norm{b_F}_1+\norm{b_{\rm out}}_1 .
\]
The same inequalities hold when $F$ is empty. Some outside coefficient
is thus at least $\theta=1/[D(1+2D/(\eta\lambda))]$.
Divide the curve into at most
$J=3+\lceil100/(\theta\sqrt\lambda)\rceil$ subarcs, each of length
at most $\pi$ and with integral of the common majorant at most $\theta/2$.
On each subarc a label chosen at its start retains positive coefficient.
The subarc stays in the open star of a vertex $e$ of $\link_F$.

We explain why this permits induction on $D-|F|$.
Represent $e$ by its unit vector in the link. On an arclength subarc
in its open star let $a(t)=\ip{p(t)}e$. The derivative of $a$ agrees at
breaks by tangential cancellation, since $e$ lies in the span of the
common simplex. Thus $a$ is one sinusoid of amplitude $A\le1$.
For $|a|<1$ write
\[
                   p=a e+\sqrt{1-a^2}\,\xi,\qquad
                   \xi\in\link_{F\cup\{i\}},
\]
where $i$ labels the vertex $e$. On each smooth piece, projection of
the great-circle plane gives a reparametrized great circle of speed
$\sqrt{1-A^2}/(1-a^2)$, by differentiation.
If $A=1$ the arc is radial. Away from $e$ both one-sided velocities
equal $(e-ap)/a'$ since $a^2+(a')^2=1$ and $-e$ is outside the open
star. For $j\notin F\cup\{i\}$ we obtain $p_j'=-(a/a')p_j$ there.
Thus the support off $F\cup\{i\}$ is constant on each side of $e$.
The arc visits $e$ at most once and uses at most two simplices. For $A<1$ the projected path is a local geodesic after
reparametrization. At a break the terms from differentiating $a$ and
$\sqrt{1-a^2}$ lie in the common simplex span. The normal components
are rescaled by the same positive factor and the normal link is unchanged.
The tangential components therefore still cancel and the angle test
applies. The projected length is at most $\pi$, because
\[
           \int_0^\pi\frac{\sqrt{1-A^2}}{1-A^2\cos^2 t}\,dt=\pi
\]
by the tangent substitution. The support outside $F\cup\{i\}$ is
unchanged by projection. Induction now applies to each subarc.

Explicitly, $B=3D J^D$ suffices. The small-$\Delta_F$ case uses at most
$3D$ labels including $F$, a constant curve uses at most $D$, and each
inductive step uses at most $J$ times the previous bound.
\end{proof}

Take $N=\max(5D+2,B+D)$. The variation argument used the Euclidean
lower bound $\lambda$ only on single faces. It never invoked a bound on
the inverse of $M_F$ in the case of small $\Delta_F$.

\section{Closing the polar argument}\label{sec:strip}
We give the length argument so it is clear which facts transfer from a
small model. We do not assume that a geodesic of the assembled complex
stays locally minimizing in a larger polar. The argument follows the
hyperbolic strip method of Rivin--Hodgson and Charney--Davis
\cite[Proposition 3.3.3 and Theorem 4.1.1, author copy pp.~23--25]{CD}.

\begin{lemma}[Lorentzian length test]\label{lem:strip}
Let a nonconstant closed path in a Lorentzian vector space consist of
finitely many unit-speed great-circle arcs in unit spheres of spacelike
subspaces. Suppose a future timelike vector pairs strictly negatively
with the entire path. If each velocity jump is zero or future causal,
the length is at least $2\pi$.
\end{lemma}
\begin{proof}
Merge consecutive arcs at zero jumps. A smooth closed great circle already
satisfies the bound. Otherwise the merged arcs have lengths $\theta_i<\pi$,
since antipodal points cannot both pair negatively with the given vector.
Write $p_i$ for the successive break points, with length $\theta_i$ from
$p_i$ to $p_{i+1}$, using cyclic indices. In the future unit hyperboloid
$\mathbb H$ set
\[
              H_i=p_i^\perp\cap\mathbb H,\qquad
              G_i=H_{i-1}\cap H_i .
\]
Each $G_i$ is nonempty and totally geodesic, since consecutive normals
span a spacelike two-plane. Inside $H_i$, unit normals of $G_i,G_{i+1}$
are the two outward tangents
\[
 a_i=\frac{p_{i-1}-\cos\theta_{i-1}\,p_i}{\sin\theta_{i-1}},\qquad
 b_i=\frac{p_{i+1}-\cos\theta_i\,p_i}{\sin\theta_i}.
\]
The jump $a_i+b_i$ is nonzero future causal. Thus all points of $G_i$
pair negatively with $b_i$ and all points of $G_{i+1}$ pair negatively
with $a_i$. In particular the two sets are disjoint.

Minimize $\sum_i\dd_{\mathbb H}(y_i,y_{i+1})$ over $y_i\in G_i$.
If a minimizing sequence escapes to infinity for one index, pass to a
subsequence on which that index tends to an ideal point. Bounded distances
force every other index to converge to the same ideal point. In hyperboloid
coordinates this follows by dividing each vector by its time component:
the normalized limits are future null vectors with last coordinate one
and pairwise inner products zero. They coincide, say at $h$.
All $p_i$ and hence the whole path lie in $h^\perp$.
Every causal jump in $h^\perp$ is a multiple of $h$, so the path projects
to a smooth unit-speed closed great circle in the Euclidean quotient
$h^\perp/\R h$. This proves the bound in that case.

Otherwise properness gives a minimizing polygon. All sides are nonzero,
with $[y_i,y_{i+1}]\subset H_i$. By the first variation formula the
incoming and outgoing motion vectors at $y_i$ have identical components
tangent to $G_i$. Their perpendicular components have equal lengths and
point along $b_{i-1}$ and $-a_i$ respectively, by the strict signs above.
Since $\ip{b_{i-1}}{-a_i}=\cos\theta_{i-1}$, the cosine of the
exterior turn is $b^2+(1-b^2)\cos\theta_{i-1}$, where $b$ is the length
of the common tangential component. The turn is at most $\theta_{i-1}$.

For completeness the sum of the turns is at least $2\pi$ even for a
crossing polygon. Take a point $o$ inside one side avoiding the vertices.
At $y_i$ bound the interior angle by the sum of the two angles to $o$
from the adjacent sides. Summing and using the angle sum bound in each
triangle $o,y_i,y_{i+1}$ shows that the total turn is at least the sum
of the successive angles at $o$. One of these is $\pi$ and the others
sum to at least $\pi$ by the triangle inequality for directions.
This includes coincident nonadjacent vertices. Summing the turn bounds
proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:polar}]
Suppose some $\link_F$, including the empty-face link, contains a
nonconstant closed local geodesic of length less than $2\pi$.
Lemma~\ref{lem:gallery} puts all its labels in a single model on at most
$B$ generators. Every visited face is feasible there by the face test.
Work in the orthogonal complement of $\operatorname{span}F$, itself
Lorentzian. Choose a hyperbolic point activating exactly $F$.
It pairs strictly negatively with the whole curve since each link
point has positive coefficients somewhere off $F$ and none negative
there. The velocity jumps are zero or future causal by the local calculation
in Section~\ref{sec:gallery}, which is unchanged by inclusion of models.
Lemma~\ref{lem:strip} is a contradiction.

The spherical link and closed-geodesic criterion
\cite[Lemma 1.6.1, author copy p.~6]{CD} now makes each component of
$\mathcal P$ CAT(1). Use the component containing all positive labels over $V_0$,
which are pairwise joined. Its Euclidean cone is complete and CAT(0)
by the cone theorem \cite[II.3.14]{BH}. It consists of finitely many
Euclidean simplicial cones of dimension at most $D$. The arc between
two such labels in their edge is locally geodesic and has length
less than $\pi$, so it is minimizing. Place $x_i$ at radius
$\sqrt{1-c^2}$ on the positive ray over $i$. The angular cosine for
$i\ne j$ is $(K_{ij}-c^2)/(1-c^2)$, giving exactly the claimed
squared distance. The case of at most one distinguished site is immediate.
\end{proof}

\section{Signed tree data with arbitrary degrees}\label{sec:kernels}
We verify the polar criterion for Theorem~\ref{th:pathproducts}, with $V_0=V$.
There are two scales. The eigenvalue estimate needed for short curves
will use only $D$ marked sites. The larger models used after localization
need positive definiteness but no prescribed eigenvalue bound.

\begin{lemma}\label{lem:blocks}
On a tree, put $K_{ij}$ equal to the product along the path from $i$ to
$j$, with $|u_e|\le r<1$. On any $k\ge1$ marked sites its least
eigenvalue is at least $(1-r^2)/(4k)$. Every triple satisfies
$|K_{ik}+K_{jk}|\le1+K_{ij}$. For products on chosen shortest paths
in graphs, zero between components, every block on a fixed number of
sites is positive definite for sufficiently large girth, uniformly in
the parameters.
\end{lemma}
\begin{proof}
Start with a fair random sign at a root. Multiply along edges by
independent signs of means $u_e$. The resulting signs $\sigma_i$ have
second moments $K_{ij}$. The triple condition follows by taking expectations
in $|(\sigma_i+\sigma_j)\sigma_k|=1+\sigma_i\sigma_j$.
In a Euclidean realization with unit vectors $v_i$, the vectors
\begin{equation}\label{eq:innovation}
 z_i=v_i\ \text{at the root},\qquad
 z_i=\frac{v_i-u_{ip}v_p}{\sqrt{1-u_{ip}^2}}\ \text{otherwise},
\end{equation}
where $p$ is the parent, are orthonormal. In parent-first order, every
earlier site is reached through $p$. The triangular change of basis
thus gives, on a tree with $m$ vertices,
\[
     y^\top K^{-1}y
       =y_{\rm root}^2+\sum_{i\ne{\rm root}}
                         \frac{(y_i-u_{ip}y_p)^2}{1-u_{ip}^2},
     \qquad \tr K^{-1}\le\frac{2m}{1-r^2}.
\]
For a set of $k$ marks use the minimal spanning subtree, suppressing
unmarked vertices of degree two and multiplying their path parameters.
The resulting tree has at most $2k$ vertices by the degree sum formula.
The estimate passes to the principal block of marks.

For the last assertion take any sequence of such marked blocks with
girth tending to infinity. Pass to a subsequence on which every marked
distance is eventually constant or tends to infinity. Finite limiting
distance partitions the marks into classes. In each class the union
of the chosen paths has bounded total length and is eventually a tree.
The preceding uniform estimate applies in each class, while all entries
across classes tend to zero. This proves the assertion by contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pathproducts}]
Put $D=1+\floor{((1+r)/(1-r))^2}$ and $\lambda=(1-r^2)/(8D)$.
Choose $0<c_0<c_1<\sqrt{(1-r)/2}$ and $\eps>0$ so that
\begin{equation}\label{eq:kappa}
    \kappa=c_0\sqrt{\frac{1-r}{1+r}}-
                      \frac{\eps}{\sqrt{1-r^2}}>0,\qquad
     (c_0-\eps)^2+D\kappa^2>1 .
\end{equation}
Indeed, the second left side tends to
$(1-r)/2+D(1-r)^2/[2(1+r)]>1$ as $c_0$ increases to its endpoint
and $\eps$ decreases to zero. Fix $N$ from Theorem~\ref{th:polar}.
Take $R$ a sufficiently large positive integer and put
\[
 m=2RN,\qquad L=m,\qquad \delta=r^{2R},\qquad g=4R(N+1)+1 .
\]
In particular $\delta\ge r^{L+1}$. We require
\begin{equation}\label{eq:R}
   m^2\delta\le(1-r^2)/8,\qquad 2\delta<1-r,\qquad
   1+\frac{4D\delta}{1-r^2}<(c_0-\eps)^2+D\kappa^2 .
\end{equation}

For $W\subseteq V$ close under the rule that with every pair at distance
at most $2R$ we include its shortest path. For $1\le|W|\le N$ this yields a
forest on at most $m$ sites, with components isometric in graph distance
and different components separated by more than $2R$.
Indeed start with the sites as singleton components, repeatedly adding
a shortest path between sites in different components at distance at most
$2R$. Each addition merges at least two components so at most $2R(N-1)$
edges are added in total. A cycle, or a distinct path of no greater length
between two sites in the same component, would violate the girth bound.
Consequently each component contains every required internal path and
the procedure gives exactly the closure. This also justifies monotonicity
by the least-closed-set description.

Within a component every entry is the exact tree product since its diameter
is at most $L$. Across components all entries have magnitude at most
$\delta$. Deleting the latter entries changes the operator norm by at most
$m\delta$ by the row sum bound. Lemma~\ref{lem:blocks} and \eqref{eq:R}
give positive definiteness on the whole closure. For at most $D$ marks
use the lemma on those marks separately in each component and the error
$D\delta$ to obtain the bound $\lambda$. For triples take the model
generated by the three sites. The triple test holds within a component.
If $i,j$ are together and $k$ elsewhere, use $2\delta<1-r$.
If $i,j$ are separated and all three are distinct, use
$r+\delta<1-\delta$. Repeated sites are immediate.
The other inequality of \eqref{eq:triple} follows from $2c^2<1-r$
for $c\in(c_0,c_1)$.

It remains to bound the number of nearly active slabs in any model.
If $D+1$ sites were nearly active, root one component at such a site.
Root the others arbitrarily and use \eqref{eq:innovation}. At a feasible $x$
in the closed unit ball with $|v_i\cdot x|\ge c-\eps$ we have
$|z_i\cdot x|\ge\kappa$. This follows at a nonroot site from
\[
 \frac{c(1-|u_{ip}|)-\eps}{\sqrt{1-u_{ip}^2}}
 \ \ge\ c_0\sqrt{\frac{1-r}{1+r}}-\frac{\eps}{\sqrt{1-r^2}},
\]
and at a root from $c-\eps\ge\kappa$.
Between components $|z_i\cdot z_j|\le4\delta/(1-r^2)$.
For the selected $D+1$ sites the Gram matrix of the $z_i$ thus has norm at
most $1+4D\delta/(1-r^2)$ by the row sum bound. Its nonzero eigenvalues
are those of $\sum_i z_i z_i^\top$, giving
\[
 (c_0-\eps)^2+D\kappa^2\le\sum_i|z_i\cdot x|^2
            \le1+4D\delta/(1-r^2).
\]
This contradicts \eqref{eq:R} and verifies the
last requirement of Theorem~\ref{th:polar}. The order of choices
in \eqref{eq:kappa}--\eqref{eq:R} involves no degree bound.
\end{proof}

\section{What local sign tests can see}\label{sec:signs}
A sign representation of a matrix on $S$ means random variables
$X_i\in\{-1,1\}$ with $\E X_iX_j=K_{ij}$. It gives a spherical
Euclidean realization, and $\dd_{ij}^2/4$ is a probability of separation
by a cut. Representations on different sets need not have compatible
marginals. We call them \emph{consistent} if their laws agree on overlaps.

\begin{theorem}[Local tests in one cone]\label{th:signs}
Fix $0<r<1$. For all sufficiently large integers $g$, let $G$ be a finite
simple graph of girth at least $g$. Set $h=\lfloor(g-1)/2\rfloor$.
Use signed edge parameters
in $[-r,r]$, taking their path products to distance $h$ and zero beyond.
There exists $a_r>0$ such that the resulting $K$ has sign representations
on every set of at most $\exp(a_r g)$ vertices and consistent ones
on sets of at most $a_r g$ vertices. Its whole distance table
$\dd_{ij}^2=2(1-K_{ij})$ is realized in the cone of
Theorem~\ref{th:pathproducts}.

If every parameter has magnitude $r$, the transformed matrix
$\widehat K=(2/\pi)\arcsin K$ (entrywise) has \emph{consistent} sign
representations on all sets of at most $\exp(a_r g)$ vertices. Its distances
$\widehat{\dd}_{ij}^2=2(1-\widehat K_{ij})$ also occur in one complete
polyhedral CAT(0) cone of dimension bounded in terms of $r$ alone.
\end{theorem}

Even with consistency, the sharp limit of Theorem~\ref{th:main} persists
for every prescribed test size $k$ with $\log k=o(g)$. Indeed take all
parameters $-r$. For fixed $r$ use the transformed matrix, apply the
sampling estimate of Section~\ref{sec:mixing} with a growing block size,
and then let $r$ tend to one. The transformed edge entry tends to $-1$.
These laws have no global sign extension when $\rho(G)<(2/\pi)\arcsin r$,
by the trace argument in Section~\ref{sec:intro}.

Our starting points are the random partitions, local spherical models
and hyperplane rounding in \cite[Theorems 3.1, 5.2, 5.3 and \S9]{CMM}.
They obtain polynomially
many rounds of Sherali--Adams on particular families of graphs.
Our concern here is simultaneous realization of the entire table in
bounded geometric dimension for arbitrary graphs of large girth.

\subsection{Recovering exact products}
A singleton gets a fair sign. Let $k\ge2$, $t=(1+r)/2$, $q=r/t<1$.
We prove the first assertion if
\begin{equation}\label{eq:signmargin}
                   (2gk^2)^2 t^h < \frac{(1-q^2)^2}{64k^3}.
\end{equation}
This covers the pair correlations for $k=\lfloor\exp(a_r g)\rfloor$
when $a_r$ is small enough.
The cone is already available since eventually $h\ge L$.

For any such set of marks let $H$ consist of the marks and the paths of
length at most $h$ between them. It has $n\le k+\binom k2(h-1)\le gk^2$ vertices.
Retain edges independently with probability $t$. The event $B$ that some
simple path of $h$ edges survives has probability at most $\binom n2 t^h$,
since a path of that length is determined by
its two endpoints. On this bad event use independent fair signs.
Otherwise the retained graph is a forest of component diameters less
than $h$. Use independent fair root signs, and independent sign
multipliers of means $u_e/t$ on its edges. Between two distinct marks
a conditional correlation is zero unless their unique short path was
retained, in which case it is the product of the means along that path.
For a path of length $l\le h$, its retention probability $t^l$ cancels
the factor $t^{-l}$ in that product. Excluding the bad event therefore
costs at most its probability in each pair moment, even when $l=h$.

Here is why those errors can be removed. In a good forest discard components
without marks, prune unmarked leaves and suppress unmarked vertices
of degree two. By the degree sum, each remaining tree with $j\ge2$
marks has at most $j-2$ unmarked vertices. A lone mark stays by itself.
Thus at most $2k$ vertices remain. By symmetry we may choose new roots.
The new multiplier means have absolute value at most $q$.
Take any quadratic form $F=\sum_{i<j}a_{ij}X_iX_j$ on the marks, extending
coefficients by zero and listing parents before children. Write
$\|a\|_1=\sum_{i<j}|a_{ij}|$.

Reveal the signs in this order. The martingale differences of the
conditional expectations of $F$ are
\[
        (X_j-v_j X_{p(j)})\sum_{i<j} b_{ij} X_i ,
\]
where $v_j$ is the multiplier mean, with the parent term zero at roots.
Indeed, in reverse order replace $X_j$ by its conditional mean in each
current term $b_{ij} X_i X_j$, using $X_i^2=1$. Each elimination
contributes at most $|b_{ij}|$ to one earlier coefficient or a constant.
Consequently $\|a\|_1\le2\sum_{i<j}|b_{ij}|$, counting original terms
as final coefficients less all contributions from later eliminations.
On each prefix the covariance has least eigenvalue at least
$(1-q^2)/(4k)$ by the inverse trace estimate in Lemma~\ref{lem:blocks}.
Orthogonality of martingale differences gives
\[
 \operatorname{Var}(F\mid\text{forest})
    \ge \frac{(1-q^2)^2}{4k}\sum_{i<j}b_{ij}^2
    \ge \frac{(1-q^2)^2}{32 k^3}\|a\|_1^2 .
\]
Independent signs on the bad event obey the same bound. It therefore
holds unconditionally. Since
$\operatorname{Var}F\le2\|a\|_1(\max F-\E F)$ by the range of $F$,
\eqref{eq:signmargin} gives $\sum_{i<j}a_{ij}K_{ij}\le\max F$ for every
$a$. Separation from the convex hull of sign moment vectors proves
the assertion about pair moments.

\para{Consistent laws for the original products.}
For a set $A$ of marks prescribe the moment $\E\prod_{i\in A}X_i$ as
the product of $u_e$ over an edge set of size at most $h$ whose odd-degree
vertices are exactly $A$, or zero if no such set exists. This set of
edges, if present, is unique by the girth bound applied to the symmetric
difference. It is a forest decomposable into paths between marks, so it
lies in $H$. The empty moment is one.

In the good forest the conditional moment on $A$ is the corresponding
product of multiplier means over its unique edge set with this boundary,
or zero if none exists. Indeed each root sign must occur evenly and
an edge multiplier survives precisely when its descendant subtree
contains an odd number of marks in $A$.

Fix nonempty $A$. If its prescribed short edge set $E_A$ exists,
the contribution when $E_A$ survives and $B$ does not occur differs
from the prescribed moment by at most $\Pr(B)$, by the retention
calculation and uniqueness in a forest. Other edge sets can contribute
even on $B^c$. For example, four marks splitting a nine-cycle into arcs
of lengths $2,2,2,3$ admit the two alternating arc choices of sizes
four and five. Either alone has component diameters smaller than four.
Any such alternative, or any solution when no $E_A$ exists, has more
than $h$ edges by girth. Its conditional moment has magnitude at most
$q^{h+1}\le t^h$ since $r\le t^2$. Thus the total error is at most
$\Pr(B)+t^h\le(2gk^2)^2t^h$.

Each sign assignment has probability at least $((1-q)/2)^{2k}$, by
the pruned forest description, also valid as a lower bound on the bad
event. Fourier inversion on the sign cube changes each probability by
at most the largest change in a moment, since the formula is a signed
average of moments. Hence the prescribed moments define probability
laws whenever $(2gk^2)^2t^h<((1-q)/2)^{2k}$. This holds for $k\le a_r g$
after reducing $a_r$ and increasing the girth threshold. The moments
depend only on $A$, proving consistency.

\subsection{Consistency and mixtures of powers}
For the exponential range we now change the kernel. As in
\cite[Theorem 3.1, p.~6]{CMM}, on each set take a centered Gaussian of covariance $K$ restricted to
that set and use the signs of its coordinates. The laws are consistent
because Gaussian marginals are determined by their covariances. The
probability of separation for a pair is $\arccos(K_{ij})/\pi$, by
rotation invariance in their plane. This gives $\widehat K$.

To get one bounded-dimensional cone, the power series of
$(2/\pi)\arcsin x$ expresses $\widehat K$ as an average of odd
entrywise powers of $K$ with positive weights summing to one.
Equivalently, keep the edge signs and average path products of common
magnitude $a$ over a probability measure $\nu$ on $[0,r]$ supported on
$r,r^3,r^5,\ldots$. We prove the construction for any fixed probability
measure on $[0,r]$ with infinite support. Finite mixtures follow from
finite Euclidean products of the individual cones, scaling the points
by square roots of the weights.

Write $K(a)$ for the corresponding signed product matrix cut off at $h$.
Let $b=\sqrt r$ and introduce levels $s=0,\ldots,S$ over every vertex.
Only level zero is distinguished. Use the matrix
\[
       Q_{is,jl}=\int (a/b)^{s+l} K(a)_{ij}\,\dd\nu(a),
       \qquad 0^0=1 .
\]
Choose $0<c_0<c_1<\sqrt{(1-r)/2}$, $0<\eps<c_0(1-b)$ and $S$
large enough that $b^S<c_0-\eps$. Put $\kappa=c_0(1-b)-\eps$,
$D=S\lceil2/\kappa^2\rceil$.
The level matrix $W_{sl}=\int (a/b)^{s+l}\dd\nu(a)$ has least eigenvalue
$\omega>0$ since no nonzero polynomial of degree at most $S$ vanishes
on the support. Set $\lambda=\omega(1-r^2)/(8D)$ and choose $N$ by
Theorem~\ref{th:polar}.

Use the forest closure of Section~\ref{sec:kernels} on projected sites,
including every level above the closure. Choose $R$ after $N$ and then
$g$ large enough that $g>4R(N+1)$ and $h\ge m=2RN$.
In each component on any $j$ underlying vertices, the principal block
on all their levels is bounded below by
$\omega(1-r^2)I/(4j)$, by applying Lemma~\ref{lem:blocks} inside
the integral to coefficients $\sum_s y_{is}(a/b)^s$.
Entries across components are bounded by $\delta=r^{2R}$. Thus
$m(S+1)\delta<\omega(1-r^2)/(8m)$ suffices for both eigenvalue
requirements. Since $\omega\le W_{00}=1$ and $D<m$, this also gives
$2\delta<1-r$ and $4D\delta<1$. The diagonal entries are at most one. For the triple
test with two distinguished sites use the ordinary triple test for
each $K(a)$, as proved in Section~\ref{sec:kernels}, multiplying the
left side by $(a/b)^s\in[0,1]$ at the third site and integrating.

In a model with Gram vectors $v_{i,s}$, level $S$ cannot be nearly active
since its vector has norm at most $b^S$. At a fixed lower level form
\[
       z_{i,s}=v_{i,s}-\sigma_{ip} b v_{p,s+1}
\]
at each nonroot, where $p$ is its parent and $\sigma_{ip}$ the edge sign.
At roots use $z_{i,s}=v_{i,s}$. In parent-first order each difference is
orthogonal to every earlier vertex's levels in that tree. Indeed the
factor $\sigma_{ip}a$ along the first edge cancels in the integral.
It is also orthogonal to $v_{p,s+1}$, so has norm at most one.
A nearly active constraint at level $s$ forces
$|z_{i,s}\cdot x|\ge\kappa$ by the slab at level $s+1$.
Across components the inner products have magnitude at most $4\delta$.
Were $\lceil2/\kappa^2\rceil$ sites nearly active at this level, the
sum of their squared projections would be at least 2 and at most
$1+4D\delta<2$ for sufficiently large $R$. Summing the count over
levels verifies the polar criterion and completes the proof of
Theorem~\ref{th:signs}.

\subsection{Rates in the girth}
\begin{cor}\label{cor:girth}
For every finite simple graph with an edge and girth at least $g$, as
$g\to\infty$ one has
\[
 \begin{aligned}
 L_{\rm P}(G)&\ge 1/\sqrt2-O((\log g)/g),\\
 L_d(G)&\ge 1/\sqrt2-O\big(\sqrt{(\log\log g)/\log g}\big)
      \qquad\text{for some }d=O((\log g)/\log\log g).
 \end{aligned}
\]
The constants are absolute.
\end{cor}
\begin{proof}
Use all edge parameters $-r$, put $s=1-r$, and sample $k=g$ sites.
Take $s=48(\log g)/g$ for the first bound. Indeed for this $s$ or larger,
the left side of \eqref{eq:signmargin} is
$4g^6t^h\le4g^6e^{-sh/2}\le4\sqrt e\,g^{-6}$ since $h\ge g/2-1$.
The right side is at least $s^2/(256g^3)$ since $1-q\ge s/2$.
Thus the margin holds for large $g$. Every four-point set is Euclidean, so the table is
Ptolemaic. The sampling argument gives $L\ge\sqrt{(2-s)(1-1/g)}/2$,
proving the first claim.

For the cone, repeat the proof of Theorem~\ref{th:pathproducts} for small
$s$ with $D=\lceil16/s^2\rceil$, $c_0=\sqrt{s/3}$, $\eps=s^{3/2}/12$.
Then $\kappa>s/3$. The quantities $\lambda^{-1},\eta^{-1},\theta^{-1},J$
in the localization proof grow at most polynomially in $1/s$, so
$\log N=O(s^{-2}\log(1/s))$. Taking $R=\lceil s^{-4}\rceil$ makes
\eqref{eq:R} hold since $\delta\le e^{-2/s^3}$. Thus girth
$\exp(O(s^{-2}\log(1/s)))$ suffices, with $h\ge L$ as required.
Take $s=C_1\sqrt{(\log\log g)/\log g}$ with $C_1$ sufficiently large.
The same truncated kernel still satisfies \eqref{eq:signmargin} for
$k=g$, so the sampling bound above applies in this cone.
\end{proof}

\section{Cones in fixed dimension}\label{sec:lower}
Write $T$ for normalized adjacency.
In dimension one the targets are real trees (compare \cite[p.~1]{CL}).
Here is a proof that also covers incomplete targets. For a triangle
$x_1,x_2,x_3$ take nonnegative $r_i$ with $r_i+r_j=\dd(x_i,x_j)$ for $i\ne j$.
The balls of radii $r_i+\eps$ meet pairwise, hence all together by the
ball argument of Section~\ref{sec:matching} for $d=1$. As $\eps\downarrow0$,
common witnesses tend to the point of $[x_1,x_2]$ at distance $r_1$ from
$x_1$, by squared convexity along this segment. The same holds on the
other two sides, so every triangle is a tripod. Coincident vertices are
immediate. The span of finitely many points is therefore a finite metric
tree, whose distances are nonnegative combinations of cuts. A cut of vertex proportion $s$ contains at most $2(1+\rho)s(1-s)$ of the edges as a fraction of the total, by testing $T$ on its centered indicator. Integrate over the cuts, then use the uniform probability measure in $C$. This gives $L\le(1+\rho)/2$. Balanced cuts on complete graphs of growing even order give the reverse limit.

For $d\ge2$ write
\[
             D=d+1,\qquad R=\sqrt{\frac d{2D}},\qquad A=2R.
\]
Here $R$ is the Euclidean Jung constant (compare \cite[Theorem 1.3]{CL}).
We take circumradii as infima throughout. We first construct lower bounds. For the upper bound we normalize $C=2$, so the mean edge length should stay strictly below $A$. The proof has three parts.
\begin{enumerate}
\item Sections~\ref{sec:matching}--\ref{sec:scalar} give a comparison for a large matching when the distances within each side and across unmatched pairs are controlled. The budget for its matched pairs is chosen to integrate against probability weights.
\item Sections~\ref{sec:limits}--\ref{sec:selection} extract such matchings by applying finite Ramsey in small cells of a cut limit. The comparison gives the non-strict bound and rigidity of the distributions at near equality.
\item Sections~\ref{sec:jung}--\ref{sec:chains} exclude the limiting distributions. At near equality, many tuples approach equality in Jung's inequality. We show that completions of a common face of these tuples split into small components under short steps. The obstruction uses homology in two overlapping open covers. A probability measure on the neighbors of a vertex then contradicts the mixing of the two-step walk.
\end{enumerate}

We use the high-girth sequence of Section~\ref{sec:mixing}, with
degree tending to infinity and $\rho\to0$.

\subsection{Obtuse spherical simplices}
Take all cliques of the complement of $G$ with at most $d$ vertices, each realized as a spherical simplex with edge cosine $-1/d$. The corresponding Gram matrix of size $k$ is positive definite exactly for $k\le d$. Thus the complex is metric flag, and its edges have length at least $\pi/2$. It is CAT(1) by Moussong's lemma \cite[Lemma I.7.4]{Davis}. Vertices with no edge between them are at distance at least $\pi$. Indeed, the two open stars are disjoint, and any path from a vertex to the boundary of its star has length at least $\pi/2$. On each incident simplex the ordinary spherical distance from that vertex is 1-Lipschitz and takes values at least $\pi/2$ on the opposite face. These functions agree on shared faces inside the star. Each edge is minimizing since it is a local geodesic of length less than $\pi$.

The Euclidean cone is CAT(0) and has geometric dimension at most $d$. Its unit rays at the labelled vertices have distance 2 on the edges of $G$ and $s=\sqrt{2+2/d}$ on every other distinct pair. We claim that $C/2\to4/(4-s)$. Indeed, take probability weights supported on fewer vertices than the girth. Their induced graph is a forest. Put $m=\max_i\lambda_i$, root its component at a maximum, and root the other components arbitrarily. Charging each edge to its child gives $\sum_{i\sim j}\lambda_i\lambda_j\le m(1-m)$, with the sum over unordered edges. Therefore
\[
       \lambda^\top\dd\lambda
            \le s(1-m^2)+2(2-s)m(1-m)\le\frac{4}{4-s}.
\]
For any probability law $\lambda$ the empirical weights $\widehat\lambda$ from $k$ independent samples have
\begin{equation}\label{eq:sample}
          \E \widehat\lambda^\top\dd\widehat\lambda
                       =(1-1/k)\lambda^\top\dd\lambda.
\end{equation}
Take $k$ tending to infinity below the girth. For the matching lower estimate, place mass $(2-s)/(4-s)$ at a center and distribute the remainder evenly over its neighbors. The neighbors are independent in the graph and the degree tends to infinity. This proves the claim and hence the first lower bound in \eqref{eq:bounds}.

\subsection{Shorter distances at two steps}
We next modify the two-dimensional cone. In a large star, the edge lengths force a loss in the denominator if the leaves are far apart. We bring the leaves closer by routing the corresponding directions through a common auxiliary vertex. The following quadratic form controls all finitely supported probability tests on the local trees of our graphs.
\begin{lemma}\label{lem:forest}
For any finite forest, nonnegative weights and $0\le a\le1$,
\[
    \sum_i\lambda_i^2-2a\sum_{i\sim j}\lambda_i\lambda_j
          +2a^2\sum_{\operatorname{dist}(i,j)=2}\lambda_i\lambda_j\ge0,
\]
where both pair sums are unordered.
\end{lemma}
\begin{proof}
Root each component and take a deepest nonleaf $w$. Write $t$ for the total mass of its leaf children and $g$ for the mass of its parent, or zero when absent. All terms involving the children, the square at $w$ and the parent edge sum to
\[
   (\lambda_w-at)^2-2ag(\lambda_w-at)
                        +(1-a^2)\sum_{i\text{ child of }w}\lambda_i^2 .
\]
Drop the children and replace $\lambda_w$ by $\max(0,\lambda_w-at)$. This can only decrease the displayed expression. All remaining terms involving $w$ are nonnegative distance-two terms and also cannot increase. Iterate to isolated vertices.
\end{proof}
Choose $\omega\in(\pi/4,\pi/3)$ by
\[
      u(4-b)=4,\qquad u=2\sin(2\omega),\qquad b=2\sin\omega.
\]
The left side decreases strictly from a value above 4 to one below 4. Put $\gamma=2\pi-4\omega\in(2\pi/3,\pi)$. Use a metric graph as the spherical link. There is a vertex $x_i$ and an auxiliary vertex $h_i$ for each graph vertex $i$. Add an arc of length $\omega$ from $h_i$ to each $x_j$ with $i\sim j$, and an arc of length $\gamma$ from $x_i$ to $x_j$ whenever their original graph distance is at least three.

For girth at least eight the link has no circuit shorter than $2\pi$. Without a long arc, a circuit projects to a nonbacktracking closed walk in $G$ and has at least eight short arcs. With one long arc at least four short arcs are needed, of total length $4\omega$. With two long arcs at least two short ones are needed, and $2\gamma+2\omega\ge2\pi$. Three long arcs suffice by themselves. The link is therefore CAT(1). The only nonconstant simple paths of length below $\pi$ between original vertices consist of a single long arc or two short arcs. In the two-dimensional Euclidean cone the unit points on the rays $x_i$ thus have distance 2 on graph edges, $b$ at graph distance two and $u$ on every other distinct pair.

Since $b=u-(2-u)^2/u$, Lemma~\ref{lem:forest} with $a=(2-u)/u$ gives $\lambda^\top\dd\lambda\le u$ for every probability vector with support smaller than the girth. Pairs at distance two only in the original graph give further nonpositive corrections to the energy. Equation~\eqref{eq:sample} gives $\limsup C/2\le u$. The reverse bound follows by uniform masses, since the fraction of pairs at graph distance at most two tends to zero by counting vertices in a tree ball of radius three. The ratio tends to $\xi=1/u$. Substituting $\sin\omega=2(1-\xi)$ and $\cos\omega=1/(8\xi(1-\xi))$ gives the polynomial in Theorem~\ref{th:dim}. Its signs at the two rational endpoints, together with uniqueness of $\omega$, give the stated enclosure.

This choice is optimal in the indicated one-parameter family of links. Uniform masses give the increasing upper bound $1/u$, and mass concentrated on a star gives the decreasing upper bound $1-b/4$. They agree at the root. This establishes the lower constructions of Theorem~\ref{th:dim}.

\section{Ball intersections for matchings}\label{sec:matching}
Let $X$ be a CAT(0) space of geometric dimension at most $d$.
We first show, with integral coefficients, that for every open $U\subseteq X$
\[
                         H_j(U)=0 \qquad (j\ge d\ge1).
\]
Compare \cite[\S2.1]{CL}. We give the argument without any local
completeness assumption. A singular $j$-cycle in $U$ has compact support
$K$ and bounds in the contractible space $X$. Let $L$ be the compact
union of $K$ and the images of the simplices of a filling. Choose
$\eps>0$ so the $3\eps$-neighborhood of $K$ lies in $U$. Since
$\dim L\le d$, a finite relatively open cover of $L$ can be chosen
with mesh less than $\eps$ and multiplicity at most $d+1$.

A subordinate partition of unity maps $L$ to the nerve $N$ and $K$
to the full subcomplex $N'$ on the members meeting $K$. The image
cycle bounds in $N$, hence in $N'$ since $H_j(N')\to H_j(N)$ is
injective. Indeed, in simplicial homology $N$ has no $(j+1)$-chains.
Map $N'$ back to $X$ by choosing a point in each member and extending
over simplices by geodesic coning from the first vertex in a fixed order.
The maps agree on faces. Each simplex maps into the convex $\eps$-ball
about any point common to its members, hence into $U$. On $K$ we may
use the original point as this common point. The composite is thus
within $\eps$ of the inclusion and geodesically homotopic to it in $U$.
This proves the vanishing.

The nerve of a finite indexed family of open balls has one vertex per
ball and one simplex per subfamily with nonempty intersection. Its
homology also vanishes in degrees at least $d$. Indeed the union is a
metric space, hence paracompact, and all nonempty intersections are
convex. The partition of unity map is a homotopy equivalence
\cite[Proposition 4G.2 and Corollary 4G.3]{Hat}, also for each subfamily. We may keep repeated balls as separate indices.

This proves the finite Helly property for balls. In a minimal family
of $m$ balls with empty intersection the nerve is a simplex boundary,
a sphere of dimension $m-2$. Hence $m\le d+1=D$.

Take $D+1$ pairs of points $x_i,y_i$ in $X$, and write
\[
   e=\min_i\dd(x_i,y_i),\qquad
   \dd(x_i,x_j)\le u,\quad \dd(y_i,y_j)\le v,\quad
   \dd(x_i,y_j)\le t\qquad(i\ne j).
\]
A transversal chooses at most one point from each pair. A transversal of size $D$ has type $p$ if it takes $p$ first-side points. The following variation of the topological colourful Helly principle \cite{KM} allows the radii to depend on the type.

\begin{lemma}\label{lem:path}
For each $1\le p\le D$ suppose there are nonnegative radii $r_p,s_p$ with $r_p+s_p\le B$. Suppose every transversal of size $D$ of either type $p-1$ or type $p$ has its balls meeting after any common positive enlargement of the radii, using $r_p$ on the first side and $s_p$ on the second. Then $e\le B$.
\end{lemma}

\begin{proof}
Suppose $e>B$ and fix $B'\in(B,e)$. For $0<r<B'$ use open balls of radii $r,B'-r$ on the two sides. Their nerve $N(r)$ is a subcomplex of the boundary $S^D$ of the $(D+1)$-dimensional crosspolytope, since the two balls of a pair are disjoint. Let $I_p$ be the set of $r$ for which every transversal of size $D$ of type $p$ yields a simplex of $N(r)$. Each $I_p$ is open and is an interval by convexity of distance along geodesics between witnesses. By hypothesis $I_{p-1}\cap I_p\ne\varnothing$ for $1\le p\le D$.

Orient the ambient sphere and sum its oriented $D$-facets with at most $p$ first-side points. Each ridge has two completions with opposite boundary signs. If it
has $j$ first-side points, the completions have $j$ and $j+1$.
Thus precisely the ridges of type $p$ survive in the boundary, each
with coefficient $\pm1$. At $r\in I_p$ this cycle bounds in $N(r)$ since $D-1=d$. Write $Z$ for the oriented fundamental chain of the ambient sphere
and $Z_p$ for the partial sum just described. The nerve contains a
simplicial chain $W$ with $\partial W=\partial Z_p$. The ambient sphere
has no simplices of dimension $D+1$, so $W-Z_p=kZ$ for an integer $k$.
In the chosen orientations the coefficients of $W$ are $1+k$ on the
first group of facets and $k$ on the rest. Thus either every facet with
at most $p$ first-side points is present, or every facet with more than
$p$ is present. Call these the lower and upper choices. They cannot both hold since $H_D(N(r))=0$. Each is an open condition, so the choice is constant on the interval $I_p$.

On $I_{p-1}\cap I_p$ every facet with exactly $p$ first-side points has its entire boundary in the nerve. The facet itself must be present, since otherwise the induced subcomplex on those vertices would be a $(D-1)$-sphere. Hence the choices on $I_{p-1}$ and $I_p$ agree. Opposite choices in either order would include the entire sphere. But on $I_0$ the all-second-side facet must be present by the same induced-boundary argument, forcing the lower choice. On $I_D$ the all-first-side facet forces the upper choice. This contradiction proves the lemma.
\end{proof}

\begin{lemma}\label{lem:variance}
For points $z_i$ with nonnegative radii $b_i$, their balls meet after every common positive enlargement if
\begin{equation}\label{eq:variance}
       \frac12\sum_{i,j}\lambda_i\lambda_j\dd(z_i,z_j)^2
                             \le\sum_i\lambda_i b_i^2
         \quad\text{for every probability vector }\lambda .
\end{equation}
\end{lemma}
\begin{proof}
For $F(z)=\sum_i\lambda_i\dd(z,z_i)^2$ one has
\begin{equation}\label{eq:inf}
              \inf F\le \frac12\sum_{i,j}\lambda_i\lambda_j\dd(z_i,z_j)^2 .
\end{equation}
Indeed, take $z$ with $F(z)\le\inf F+\delta$, move a fraction $s\in(0,1)$ from $z$ toward $z_i$, and average the CAT(0) squared convexity inequalities over $i$. This gives
\[
  \inf F\le (1-s)^2F(z)+s\sum_{i,j}\lambda_i\lambda_j\dd(z_i,z_j)^2.
\]
Let $\delta\to0$, then divide by $s$ after collecting terms and take $s\to0$. The upward closure in Euclidean space of the vectors $(\dd(z,z_i)^2-b_i^2)_i$ is convex by squared convexity. If zero lay outside its closure, strict separation would give a nonnegative probability vector with $\inf F>\sum_i\lambda_i b_i^2$, contradicting \eqref{eq:variance} and \eqref{eq:inf}.
\end{proof}
\subsection{A dimension gap on finite graphs}
Before the sharp asymptotic comparison, we record a quantitative bound
that works even at fixed spectral radius. It uses just one scale of balls.
\begin{cor}\label{cor:finite}
In any CAT(0) space of geometric dimension at most $d\ge1$, for any
finite reversible walk with $\rho\le1/3$ and $C\le1$, writing $D=d+1$,
\[
          \tfrac12-\ell^2\ \ge\
             \max\left\{\frac{1-3\rho}{(84D)^2},\frac{1}{(144D)^4}\right\}.
\]
\end{cor}
\begin{proof}
Use $v,\delta$ as in Lemma~\ref{lem:saturation}. We show
$\delta+6\sqrt v\ge 1/(12D)$. Otherwise, by \eqref{eq:concentrate}
the event $\ell\dd(I,I')>1/2-1/(6D)$ has probability $p>1/2$.
Every such edge has squared length greater than $1/2-1/(3D)$
since $\ell\le1/\sqrt2$.

Draw $D$ independent edges conditioned on this event. Each endpoint
law is bounded by $\mu/p$. For each ordered pair of different edges,
sum $(\dd(x,y)^2-1/4)_+^2$ over the four choices of an endpoint from each.
The expectation of the sum over all ordered pairs is at most
\[
           4D(D-1)p^{-2}\tfrac94 v\ \le\ 36D^2 v\ <\ 1/144
\]
because $(\dd^2-1/4)_+\le(3/2)|\dd-m|$. Fix an outcome with sum below
$1/144$. All cross distances squared are then below $1/3$, while the
matched ones exceed $1/3$. Thus all endpoints are distinct.
For any transversal of size $D$ and any probability vector
$\lambda$, Cauchy--Schwarz on the off-diagonal entries yields
\[
 \sum_{i,j}\lambda_i\lambda_j\dd_{ij}^2
   \le\tfrac14\Big(1-\sum_i\lambda_i^2\Big)+\tfrac1{12}\sum_i\lambda_i^2
   \le\tfrac14-\frac{1}{6D}.
\]
By Lemma~\ref{lem:variance} every transversal has its balls meeting at
any common radius slightly above $\sqrt{1/8-1/(12D)}$. Choose one such
radius small enough to keep paired balls disjoint. The nerve of the
$2D$ balls is then a crosspolytope boundary of dimension $d$, impossible.
This proves the claim. Finally $\delta\le1$,
$(1-3\rho)v\le\delta$ and $v^2\le9\delta$. Thus
$\delta+6\sqrt v\le12\delta^{1/4}$ and
$\sqrt{1-3\rho}(\delta+6\sqrt v)\le7\sqrt\delta$.
\end{proof}
The same argument gives $\tfrac12-\ell^2\ge c/(84D)^2$
throughout the larger range $\rho\le1/3+c$ of
Proposition~\ref{prop:endpoint}. Indeed $cv\le\delta\le1/2$ gives
$\sqrt c(\delta+6\sqrt v)\le7\sqrt\delta$, and Lemma~\ref{lem:saturation}
requires no contraction for \eqref{eq:concentrate}.

\subsection{The two radii for each type}
Put
\[
                   a_j=\sqrt{\frac{j-1}{2j}}\quad (j\ge1),\qquad a_D=R.
\]
For a transversal with $p$ first-side and $q=D-p$ second-side points, let $z$ be the total mass on the first side. By Cauchy--Schwarz within each side it suffices for \eqref{eq:variance} to have
\begin{equation}\label{eq:budget}
 z^2 a_p^2 u^2+(1-z)^2 a_q^2 v^2+z(1-z)t^2
                         \le z r^2+(1-z)s^2
\end{equation}
for all $z\in[0,1]$. At $p=0$ or $q=0$ omit the absent term and take $z=0$ or $z=1$, respectively. This test is linear in the squares of the radii and distance bounds. For $p,q>0$, dividing by $z(1-z)$ and minimizing over $z/(1-z)$ gives the equivalent conditions
\begin{equation}\label{eq:budget2}
 \begin{aligned}
 r&\ge a_pu,\qquad s\ge a_qv,\\
 t^2&\le r^2+s^2+2\sqrt{(r^2-a_p^2u^2)(s^2-a_q^2v^2)} .
 \end{aligned}
\end{equation}

\section{A scalar comparison for integration}\label{sec:scalar}
Assume now that the distance bounds satisfy
\begin{equation}\label{eq:domain}
    0\le u,v\le1,\qquad
    \max\{u/2,v/2,\sqrt{uv/2}\}\le t\le1+\sqrt{(1-u)(1-v)}.
\end{equation}
These restrictions will follow from the probability energy and the CAT(0) quadrilateral inequality on homogeneous sets of points.
\begin{prop}\label{prop:scalar}
Write
\[
   \alpha=\begin{cases}1/2&D=3,\\ A/(D-1)&D\ge4,\end{cases}
   \qquad\beta=A/2,\qquad w=\sqrt{(1-u)(1-v)} .
\]
Under \eqref{eq:domain}, one has
\begin{equation}\label{eq:scalar}
                   e\le B(t):=A+(\alpha+\beta w)(t-1).
\end{equation}
The bound is strict if $t\ne1$. Both conclusions hold for limits of matched configurations with the displayed distance bounds holding up to vanishing errors.
\end{prop}
The dependence of the coefficient on $w$ will allow the term after $A$ to be integrated by two separate tests of the probability energy.

\subsection{Large distances across the matching}
Suppose $1\le t\le1+w$. For $D\ge4$ we first prove
\begin{equation}\label{eq:strong}
                          e^2\le t^2+(1-2/D)uv .
\end{equation}
Use $(zu)^2/p+((1-z)v)^2/q\ge(zu+(1-z)v)^2/D$ in \eqref{eq:budget}, with the evident convention for zero counts. The left side of \eqref{eq:budget} is at most
\[
 R^2\big(zu^2+(1-z)v^2\big)+z(1-z)H,\qquad
 H=t^2-\tfrac12(u^2+v^2)+\tfrac1{2D}(u-v)^2\ge0 .
\]
Since $z(1-z)(u+v)^2\le zu^2+(1-z)v^2$, take
\[
            (r,s)=\sqrt{R^2+H/(u+v)^2}\,(u,v)
\]
for every transversal. The sum squared equals the right side of \eqref{eq:strong}. Apply Lemma~\ref{lem:path}. If $u=v=0$, the triangle inequality gives $e\le t$ directly.

The square root of the right side in \eqref{eq:strong} is convex in $t$. To prove the affine upper bound \eqref{eq:scalar}, check $1$ and $1+w$. At 1 use $uv\le1$. At $1+w$, use $\sqrt{uv}+w\le1$ to bound \eqref{eq:strong} by
\[
 (1+w)^2+(1-2/D)(1-w)^2 = A^2+4w/D+A^2w^2 .
\]
This is at most $(A+\alpha w+\beta w^2)^2$, strictly for $w>0$, since $2A\alpha=4/D$ and $2A\beta=A^2$.

For $D=3$ use the integer counts in \eqref{eq:budget2}. Put $h=1-w$ and take
\[
        B=\max\left\{A,\frac{t^2}{\sqrt{t^2-h^2/4}}\right\}.
\]
If $h=0$, then $u=v=0$. Otherwise use $r=bu,s=bv$ where $b=B/(u+v)\ge B/(2h)\ge R$. Here $u+v\le2(1-w)$ by the arithmetic--geometric mean inequality. For either mixed count, the right side in \eqref{eq:budget2} equals
\[
             B^2-J(b)uv,\qquad J(b)=2b^2-2b\sqrt{b^2-1/4}.
\]
By rationalization $J$ is decreasing, so the expression is at least
\[
          B^2-J(B/(2h))h^2
             =\tfrac12B\big(B+\sqrt{B^2-h^2}\big)\ge t^2 .
\]
Thus $e\le B$. The function $t^2/\sqrt{t^2-h^2/4}$ is convex for $t\ge1$, by two differentiations. At 1 its value is at most $A$. At the other endpoint expand to get
\begin{align*}
 &\left((1+w)^2-\tfrac14(1-w)^2\right)
          \left(A+\tfrac12w+\tfrac A2w^2\right)^2-(1+w)^4\\
 &\hspace{55pt}\ge w\left(\tfrac{19}{100}-\tfrac{93}{100}w+\tfrac54w^2\right)\ge0 .
\end{align*}
The first inequality uses $\sqrt3>173/100$, and the last quadratic has negative discriminant. This proves \eqref{eq:scalar} for $t\ge1$ with the asserted strictness.

\subsection{Small distances across the matching}
Suppose $t\le1$. By symmetry take $u\ge v$. If $u=0$, use $e\le t$ and $\alpha+\beta<A$. Otherwise write
\[
       x=v/u,\qquad \theta=\max\{1/2,\sqrt{x/2}\},\qquad t_0=u\theta.
\]
Then $t_0\le t\le1$. The budget $B(t)$ has nonnegative intercept and slope, so $B(t)^2$ is concave as a function of $t^2$.

For consecutive types $0,1$ take $r=0,s=\max\{Rv,t\}$ in \eqref{eq:budget}, and symmetrically for $D-1,D$. We check $B(t)>\max\{Ru,t\}$ below. For consecutive types $p-1,p$ with $2\le p\le D-1$, use
\[
                 r_0=a_pu,\qquad s_0=a_{D+1-p}v
\]
at $t=t_0$. Both types pass \eqref{eq:budget2} since $r_0^2+s_0^2\ge(u^2+v^2)/4\ge t_0^2$. At $t=1$ use $r_1=s_1=R$, valid by \eqref{eq:budget} since all distances under consideration are at most 1. We will show
\begin{equation}\label{eq:endpoint}
                           2(r_0^2+s_0^2)<B(t_0)^2 .
\end{equation}
Interpolate $r^2,s^2$ linearly as functions of $t^2$. Both instances of \eqref{eq:budget} persist by linearity. By \eqref{eq:endpoint}, $2(r_1^2+s_1^2)=B(1)^2$ and concavity,
\[
                       (r+s)^2\le 2(r^2+s^2)\le B(t)^2,
\]
with strictness in the last step for $t<1$. Lemma~\ref{lem:path} then proves the claim.

For the endpoint estimates use $w\le1-u(1+x)/2$, whence
\[
        B(t_0)\ge A-\big(\alpha+\beta(1-u(1+x)/2)\big)(1-u\theta).
\]
The right side is concave in $u\in[0,1]$ for fixed $x$ and positive at zero. To prove \eqref{eq:endpoint} and $B(t_0)>\max\{Ru,t_0\}$ it therefore suffices to take $u=1$. Here $\alpha+\beta(1-x)/2\le\alpha+\beta/2<1$ and $\alpha+\beta<A$. This gives the latter estimate since $\theta\ge1/2$. The same estimate holds at $t=1$, hence throughout by affinity.

For \eqref{eq:endpoint}, at $u=1$ use
\[
        2a_p^2+2x^2a_{D+1-p}^2
              \le \frac{2(D-1)}{D+1}-\tfrac12(1-x^2),
\]
by $1/p+1/(D+1-p)\ge4/(D+1)$ and $a_{D+1-p}\ge1/2$. We need only
\begin{equation}\label{eq:three}
  \sqrt{\frac{2(D-1)}{D+1}-\tfrac12(1-x^2)}
       +\left(\alpha+\tfrac\beta2(1-x)\right)(1-\theta)<A.
\end{equation}
The left side is convex on each of $[0,1/2]$ and $[1/2,1]$. The square root is the norm of an affine vector, and the other term is a product of nonnegative decreasing convex functions on each interval. Check three endpoints.

At $x=1$, $D=3$, use $1+(1-1/\sqrt2)/2<2/\sqrt3$. For $D\ge4$ the difference between $A$ and the square root is at least $A/(2(D+1))$, enough since $(D-1)/(D+1)\ge3/5>2-\sqrt2$. At $x=0,1/2$, replace $\alpha$ by the possibly larger $A/(D-1)$. After moving the second term to the right and squaring, the right side minus the left side equals, respectively, with $z=D-3$,
\[
 \frac{z^3+32z^2+52z+16}{32D(D-1)(D+1)},\qquad
 \frac{17z^3+200z^2+276z+16}{128D(D-1)(D+1)} .
\]
Both are positive. This proves \eqref{eq:three}.

Finally, the same conclusions hold if the distance bounds on a sequence of matchings hold only up to vanishing errors. Use the radii constructed at the limiting values. Adding any fixed positive amount to each radius ensures \eqref{eq:budget} at the actual distances for all sufficiently late terms by uniform continuity on the compact weight interval. Apply Lemma~\ref{lem:path} and let the enlargement go to zero. This proves Proposition~\ref{prop:scalar}.

\section{Cut limits for coloured matchings}\label{sec:limits}
Represent a graph on $N$ vertices by a partition of $[0,1]$ into $N$ equal intervals. For an $r$-regular graph let $\nu=N\operatorname{Adj}/r$ be its step kernel. Then
\[
  \|\nu-1\|_{\square}
   :=\sup_{S,T\subseteq[0,1]}\left|\int_{S\times T}(\nu-1)\right|
    \le\rho(G)
\]
by spectral mixing, where the supremum uses measurable sets. Integrating against $\nu$ samples an oriented uniform edge. The following special case of sparse cut compactness admits a short direct proof. For general sparse graph limits see \cite{BCCZ}.

\begin{lemma}\label{lem:cut}
Suppose $\rho(G_n)\to0$. Partition all vertex pairs symmetrically into finitely many colours, and write $g_{n,c}$ for the indicator kernel of colour $c$ and $f_{n,c}=\nu_n g_{n,c}$.
\begin{enumerate}
\item Along a subsequence and after common vertex reorderings, all $g_{n,c},f_{n,c}$ converge in cut norm to measurable symmetric kernels $g_c,f_c\in[0,1]$ with $\sum_c g_c=\sum_c f_c=1$ almost everywhere.
\item Take a fixed finite complete graph with some disjoint pairs marked and one required colour on each pair. Integrate over independent uniform labels the product of the required $f_{n,c}$ on marked pairs and $g_{n,c}$ on the others. The resulting densities converge to the corresponding density for the limit kernels.
\end{enumerate}
\end{lemma}
A positive limiting density thus gives an actual occurrence in the finite graphs. The pattern may use repeated labels, which is harmless for configurations of points.

\begin{proof}
Every kernel $W$ under consideration is nonnegative and bounded by either 1 or $\nu_n$. For any partition $\mathcal Q$ into at most $k$ atoms write $W_{\mathcal Q}$ for the rectangular averages. Then
\[
       \int(W_{\mathcal Q}-1)_+\le k^2\|\nu_n-1\|_\square.
\]
Put $U_{\mathcal Q}=\min(1,W_{\mathcal Q})$. Use the sum of $\|U_{\mathcal Q}\|_2^2$ over all colours and both kinds of kernels as energy. If $\|W-W_{\mathcal Q}\|_\square>\delta$ for some $W$, refine by the two witnessing sets into $\mathcal R$ with at most $4k$ atoms. Then
\[
                    \|U_{\mathcal R}-U_{\mathcal Q}\|_2\ge\delta-o(1).
\]
Indeed the integral over the witnessing rectangle is unchanged by averaging on $\mathcal R$, and both truncations cost $o(1)$ in $L^1$ for bounded $k$. Also for every kernel the cross term $\int U_{\mathcal Q}(U_{\mathcal R}-U_{\mathcal Q})$ is $o(1)$ by the same truncation bound and conditional averaging. Hence the total energy increases by at least $\delta^2/2$ for all sufficiently large $n$. The number of such refinements is bounded since each summand of the energy is at most 1. This fixes in advance the maximum atom count needed for the $o(1)$ errors.

Starting from the trivial partition, take successive refinements giving simultaneous cut error at most $2^{-j}$ at level $j$. For each fixed number of levels this is possible for all sufficiently large $n$, with the atom counts at each level bounded independently of $n$. Let the number of levels grow slowly with $n$. The witnessing sets can be taken to be unions of vertex intervals by linearity in each set. Order the intervals lexicographically by their successive atoms in the partition tree. Pass to a diagonal subsequence on which the atom lengths, refinement patterns and truncated block values at every fixed level converge, padding by empty atoms as needed.

Each level now converges in $L^1$ to a bounded step kernel. The step limits are consistent under conditional averaging since the truncation errors vanish in $L^1$. Hence for each kernel they form an $L^2$-bounded martingale and converge in $L^2$ to a kernel in $[0,1]$. The cut errors $2^{-j}$ give the desired cut convergence. The assertions about sums follow since the original sums are 1 and $\nu_n$.

For the second part replace the marked kernels one at a time by their limits. Conditional on all other variables, the remaining factors involving either variable of the current marked pair are products of $[0,1]$-valued one-variable factors. Indeed no other marked edge touches them. The absolute replacement error is therefore at most the cut norm of the difference times the integral of the remaining factors not involving those variables, by the layer-cake formula. That remaining integral is at most 1 by discarding bounded factors and using disjointness of the remaining marked pairs and $\int\nu_n=1$. Once all marked kernels have been replaced, ordinary bounded cut-norm telescoping applies to the unmarked pairs.
\end{proof}

\section{Homogeneous matchings and near equality}\label{sec:selection}
For the rest of the proof normalize $C=2$. Every pair distance is at most 2 by the two-point test. Consider a sequence of configurations in CAT(0) spaces of geometric dimension at most $d$ on graphs with $\rho\to0$. Write $I,J$ for independent uniform vertices, and $(I,I')$ for an oriented uniform edge.

\begin{prop}\label{prop:rigid}
One has $\limsup\E\dd(I,I')\le A$. If $\E\dd(I,I')\to A$, then
\begin{equation}\label{eq:joint}
                 \dd(I,J)\to1,\qquad \dd(I,I')\to A
                 \quad\text{in probability and in }L^1 .
\end{equation}
\end{prop}

\begin{proof}
Pass first to a subsequence where the mean edge length tends to its limsup. Partition $[0,2]$ into distance bins of width at most $\delta>0$, with their lower endpoints as representatives. Use these bins as colours and pass to the cut limits of Lemma~\ref{lem:cut}, denoting the kernels by $g_t,f_e$. For
\[
                            M(x,y)=\sum_t t\,g_t(x,y)
\]
and every fixed bounded nonnegative function $h$ one has
\begin{equation}\label{eq:energy}
                \int h(x)h(y)(M(x,y)-1)\,dx\,dy\le0.
\end{equation}
Indeed in the finite graphs this follows by normalizing the masses of $h$ on the vertex intervals and rounding down. It passes to the limit by cut convergence. Also the limiting mean edge length is at most $\int\sum_e e f_e+\delta$.

\para{Within-side colours.}
Fix an integer $m\ge\max(6,D+1)$. In each dyadic interval $J$ at level $\ell$ choose a colour $u_\ell(J)$ for which the monochromatic $m$-clique density under the $g$ kernels restricted to $J$ is at least $c>0$, using independent uniform labels on $J$. The constant depends only on $m$ and the number of bins. Indeed, take a complete graph on the multicolour Ramsey number of vertices for $m$. Sample its labels independently in $J$ and conditionally sample each pair's colour independently using $g$. Some $m$-subset is monochromatic in every outcome, so taking expectations gives the required $c$. Use the selected colour as a step function $u_\ell(x)$ on $J$.

\para{Selection.}
For almost every pair $x,y$ and all colours $e,t$ with $f_e(x,y)g_t(x,y)>0$, the following configuration occurs in a finite graph for every sufficiently large $\ell$. It consists of $m$ matched pairs of points. Distances within each side have colours $u_\ell(x),u_\ell(y)$ respectively, the matched pairs are graph edges of colour $e$, and every other cross pair has colour $t$.

Indeed, in the dyadic rectangle $J_\ell(x)\times J_\ell(y)$, the proportion where either $f_e$ or $g_t$ falls below half its value at $(x,y)$ tends to zero by dyadic differentiation. Take $m$ independent labels from each interval. The product of within-side clique factors has expectation at least $c^2$. The probability of an exceptional cross pair tends to zero by a union bound. Thus the expected full product, with the marked and unmarked cross factors included, is positive for large $\ell$. The unrestricted integral is then positive as well, and Lemma~\ref{lem:cut} gives the finite occurrence.

\para{A uniform inequality.}
Write $u,v$ for the two within-side colours of any such pattern, and set $\bar u=\min(u,1)$, $\bar v=\min(v,1)$. We claim
\begin{equation}\label{eq:rounded}
 e\le A+\left(\alpha+\beta\sqrt{1-\bar u}\sqrt{1-\bar v}\right)(t-1)
                          +\varepsilon_d(m,\delta),
\end{equation}
where the nonnegative error tends to zero as $m\to\infty$ and $\delta\to0$, uniformly over the patterns. Moreover, for any fixed $b>0$, when $m$ is sufficiently large and $\delta$ sufficiently small we may subtract
\begin{equation}\label{eq:slack}
                  c_b\,\ind_{\{|t-1|+|e-A|\ge b\}}
\end{equation}
on the right for some $c_b>0$.

To verify this, consider any sequence of such patterns with $m\to\infty$ and $\delta\to0$. Extract convergent values of $u,v,e,t$ in $[0,2]$, denoting their limits by the same symbols. Uniform masses on each side give $u,v\le1$. Using pairs of indices from each side, with all four indices distinct, the triangle inequality gives $2t\ge u,v$ and the CAT(0) quadrilateral inequality gives $4t^2\ge u^2+v^2\ge2uv$. The latter inequality for quadrilaterals follows by applying squared convexity at the two diagonal midpoints. Testing total masses $z,1-z$, spread uniformly on the two sides, gives
\[
                     z^2u+(1-z)^2v+2z(1-z)t\le1
\]
for all $0\le z\le1$, since the marked pairs have vanishing fraction. By dividing by $z(1-z)$ and optimizing, this is equivalent to $t\le1+\sqrt{(1-u)(1-v)}$ given $u,v\le1$. Thus \eqref{eq:domain} holds. Apply Proposition~\ref{prop:scalar} to any $D+1$ matched pairs. At the limit equality in \eqref{eq:scalar} requires $t=1,e=A$. This proves both uniform claims by compactness.

\para{Integration.}
Apply \eqref{eq:rounded} with $u=u_\ell(x),v=u_\ell(y)$, multiply by $f_e(x,y)g_t(x,y)$ and sum over the bins. For almost every $(x,y)$ this is valid for every term of positive weight once $\ell$ is sufficiently large. All quantities are bounded, so the integrated error from pairs where it does not yet apply tends to zero as $\ell\to\infty$. The term containing $t-1$ integrates to a nonpositive number at every level by \eqref{eq:energy}, first with $h=1$ and then with $h(x)=\sqrt{1-\min(u_\ell(x),1)}$. We need no convergence of the selected colours as $\ell$ increases. We obtain
\[
                     \int\sum_e e f_e\le A+\varepsilon_d(m,\delta).
\]
Taking $m$ large and $\delta$ small proves the non-strict bound.

If the limiting mean edge length equals $A$, retain \eqref{eq:slack} in this calculation. The integral of the indicator against $f_e g_t$, summed over the bins, is at most $(\delta+\varepsilon_d(m,\delta))/c_b$. Its two marginal tests bound the probabilities of deviations by at least $b$ in the rounded edge and independent-pair laws. Those laws are the limits of the finite bin probabilities by cut convergence. Taking $m$ large and $\delta$ small proves \eqref{eq:joint}, since any proposed failure would persist on a subsequence. Boundedness gives the $L^1$ conclusions.
\end{proof}

\section{A common face near the Jung bound}\label{sec:jung}
Assume for contradiction that the limiting mean edge length is $A=2R$, so \eqref{eq:joint} holds. All vanishing errors below are along this sequence.

\subsection{Choosing the anchors}
A positive fraction of independent uniform $D$-tuples have circumradius at least $R-o(1)$. Take $D$ independent oriented uniform edges. With probability $1-o(1)$ all have lengths at least $2R-o(1)$. Open balls of radius $R-o(1)$, with slightly larger error, are disjoint within each pair. Some transversal of $D$ balls fails to meet. Otherwise the nerve is the boundary of a $D$-dimensional crosspolytope, a sphere of dimension $D-1=d$, impossible by Section~\ref{sec:matching}. Each of the $2^D$ transversals separately consists of $D$ independent uniform vertices. Thus the asserted fraction is at least $2^{-D}-o(1)$.

Call a vertex typical if its distances to all but a vanishing fraction of the vertices are $1+o(1)$. By \eqref{eq:joint} and Markov's inequality, uniform error thresholds tending slowly to zero suffice for almost every vertex to be typical. In the previous tuple test discard exceptional vertices and exceptional pair distances. By averaging, there are $d$ typical anchors $Y=\{y_1,\ldots,y_d\}$ and a set $V_*$ of typical vertices, of proportion bounded below by a positive constant, such that for every $v\in V_*$ the $D$ points
\[
                              S_v=Y\cup\{v\}
\]
have all pair distances $1+o(1)$ and circumradius at least $R-o(1)$, uniformly. They have circumradius at most $R+o(1)$ by Lemma~\ref{lem:variance}.

\subsection{Displacing an approximate center}
Take $v\in V_*$ and a point $c$ within $R+o(1)$ of every point of $S_v$. Set
\[
                       F(x)=D^{-1}\sum_{a\in S_v}\dd(x,a)^2 .
\]
Uniformly on bounded balls about $c$ we have
\begin{equation}\label{eq:lowerF}
                       F(x)\ge R^2+\dd(x,c)^2-o(1).
\end{equation}
Indeed the separation argument of Lemma~\ref{lem:variance} applied to a constant vector just below the squared circumradius gives a probability vector $\lambda$ on $S_v$ with
\[
       R^2-o(1)\le\inf_x\sum_a\lambda_a\dd(x,a)^2
            \le\tfrac12\sum_{a,b}\lambda_a\lambda_b\dd(a,b)^2
            =\tfrac12\big(1-\sum_a\lambda_a^2\big)+o(1)\le R^2+o(1).
\]
Thus $\lambda$ tends to the uniform vector, giving $F(x)\ge R^2-o(1)$ uniformly on bounded balls. It follows that $F(c)=R^2+o(1)$ and every distance from $c$ to $S_v$ is $R+o(1)$. Squared convexity at a point a fraction $s$ from $c$ toward $x$ gives $F(x)\ge R^2+(1-s)\dd(x,c)^2-o(1)/s$. Taking $s$ tending slowly to zero gives \eqref{eq:lowerF}.

Fix a constant $\tau\in(0,1)$ to be chosen below. Let $z$ be a fraction $\tau$ from $c$ toward $v$ and put
\[
                 R_v=(1-\tau)R,\qquad R_Y=\sqrt{(1-\tau)^2R^2+\tau}.
\]
Then
\begin{equation}\label{eq:displace}
             \dd(z,v)=R_v+o(1),\qquad
             \dd(z,y_i)=R_Y+o(1)\quad(1\le i\le d).
\end{equation}
For the anchors squared convexity gives the upper bounds. The average of all $D$ squared upper bounds, including that for $v$, is $R^2+\tau^2R^2+o(1)$, matching \eqref{eq:lowerF}. This gives the individual values. In particular $R_Y>R$ since $1-2R^2=1/D>0$.

Enlarge $R_v,R_Y$ by vanishing amounts so that all the corresponding open balls around $v,Y$ contain $z$. Their common intersection lies within $o(1)$ of $z$ (Figure~\ref{fig:displaced}). Indeed, at any point $x$ of this intersection substitute the radii and then apply \eqref{eq:lowerF} to get
\begin{align*}
 (1-\tau^2)R^2+o(1)
     &\ge(1-\tau)F(x)+\tau\dd(x,v)^2\\
     &\ge(1-\tau)R^2+(1-\tau)\dd(x,c)^2+\tau\dd(x,v)^2-o(1)\\
     &\ge(1-\tau^2)R^2+\dd(x,z)^2-o(1),
\end{align*}
where the last line uses squared convexity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line join=round,line cap=round,font=\small]
\begin{scope}[x=1.53cm,y=1.53cm]
\node[font=\footnotesize\sffamily,text=slate] at (0,2.24) {THE SMALL BALLS};
\foreach \x/\y in {0/1,-.8660254/-.5,.8660254/-.5}{
 \filldraw[fill=fog,fill opacity=.7,draw=heading,line width=.65pt] (\x,\y) circle[radius=.91];
}
\draw[slate!75,thin] (0,1)--(-.8660254,-.5)--(.8660254,-.5)--cycle;
\foreach \x/\y in {0/1,-.8660254/-.5,.8660254/-.5}{
 \fill[ink] (\x,\y) circle[radius=1.8pt];
}
\node[above] at (0,1) {$v$};
\node[below left] at (-.8660254,-.5) {$y_1$};
\node[below right] at (.8660254,-.5) {$y_2$};
\draw[slate,densely dashed,thin] (-.315,-.195) rectangle (.315,.25);
\node[draw=ink,circle,inner sep=.95pt] at (0,0) {};
\draw[slate,line width=.4pt] (.055,0)--(.45,.16)--(.64,.16);
\node[right] at (.63,.16) {$c$};
\end{scope}
\begin{scope}[shift={(7.72cm,.4cm)},x=10.5cm,y=10.5cm]
\node[font=\footnotesize\sffamily,text=slate] at (0,.2883) {AFTER DISPLACING THE CENTER};
\begin{scope}
\clip (-.315,-.195) rectangle (.315,.25);
\foreach \x/\y in {0/1,-.8660254/-.5,.8660254/-.5}{
 \filldraw[fill=fog,fill opacity=.8,draw=heading,densely dashed,line width=.65pt]
      (\x,\y) circle[radius=.91];
}
\draw[linegray,line width=1pt] (0,1) circle[radius=.93];
\draw[linegray,line width=1pt] (-.8660254,-.5) circle[radius={sqrt(.93*.93+.21)}];
\draw[linegray,line width=1pt] (.8660254,-.5) circle[radius={sqrt(.93*.93+.21)}];
\draw[ink,line width=.45pt] (0,0)--(0,.07);
\fill[linegray] (0,.07) circle[radius=2.4pt];
\filldraw[fill=white,draw=ink,line width=.65pt] (0,0) circle[radius=1.4pt];
\node[below] at (0,-.004) {$c$};
\node[above,text=linegray] at (0,.105) {$z$};
\node at (0,.198) {ball about $v$};
\node at (-.219,-.122) {about $y_1$};
\node at (.219,-.122) {about $y_2$};
\end{scope}
\draw[slate!70,thin] (-.315,-.195) rectangle (.315,.25);
\end{scope}
\end{tikzpicture}
\caption{An equilateral model in dimension two, with the change in radii
exaggerated for visibility. The right panel enlarges the box on the left.
The dashed circles bound the small balls. The three solid circles pass
through $z$, the unique common point of the corresponding closed balls.}
\label{fig:displaced}
\end{figure}

\subsection{Most vertices avoid the displaced point}
Uniformly in the choice of $v\in V_*$ and its approximate center $c$,
\begin{equation}\label{eq:c}
                  \dd(c,w)=R+o(1)\quad\text{for almost all vertices }w .
\end{equation}
Here almost all means all but a vanishing proportion. Indeed, by typicality of the $D$ rows of $S_v$, almost all $w$ are at distance $1+o(1)$ from every point of $S_v$. Then $S_v\cup\{w\}$ has circumradius at most $R+o(1)$ by the finite Helly property for balls applied to the intersections guaranteed by Lemma~\ref{lem:variance} for each $D$-subset. A common approximate center $c'$ satisfies $F(c')\le R^2+o(1)$ and hence $\dd(c,c')=o(1)$ by \eqref{eq:lowerF}. Thus $\dd(c,w)\le R+o(1)$ for almost all $w$. This holds at both endpoints of almost every edge by regularity, and their distance is $2R+o(1)$ by \eqref{eq:joint}. The reverse bound in \eqref{eq:c} follows.

Fix $\zeta>0$ small enough that $(R+\zeta)^2-R^2<\tau^2R^2$. Then
\begin{equation}\label{eq:z}
                      \dd(z,w)>R+\zeta\quad\text{for almost all }w .
\end{equation}
Otherwise a positive fraction of vertices would satisfy the reverse inequality along a subsequence. By spectral mixing, a positive fraction of all edges would have both endpoints in that set. Take one whose endpoints $a,b$ satisfy \eqref{eq:c} and whose length is $2R+o(1)$. Its midpoint $m$ satisfies
\[
              \dd(c,m)^2=o(1),\qquad
              \dd(z,m)^2\le(R+\zeta)^2-R^2+o(1)
\]
by the CAT(0) inequality, contradicting $\dd(z,c)=\tau R+o(1)$.

\section{Short chains and the final contradiction}\label{sec:chains}
We now use one fixed center throughout. Choose $v_0\in V_*$ and its approximate center $c$. Remove from $V_*$ the vertices failing \eqref{eq:c} for this center, leaving a set $V'$ of proportion bounded below. For each $v\in V'$, $c$ is an admissible approximate center for $S_v$. This choice makes the following separation work even along paths of unbounded length.

Put $\Delta=(A-1)^2/4>0$. Draw an auxiliary edge between two vertices of $V'$ whenever their distance is at most $1-\Delta$.
\begin{lemma}\label{lem:components}
The largest component of the auxiliary graph has vanishing proportion of the full vertex set.
\end{lemma}
\begin{proof}
Fix $s<R$ sufficiently close to $R$. Take open balls of radius $s$ around the anchors and the vertices of $V'$. Every proper subfamily of the $D$ balls indexed by $S_v$ has nonempty intersection, since its circumradius is at most $a_{D-1}+o(1)<R$ by Lemma~\ref{lem:variance}. The entire family has empty intersection. Also, for adjacent $v,w$ in the auxiliary graph and any anchor $y_i$, the $D$ balls indexed by
\[
                         \{v,w\}\cup(Y\setminus\{y_i\})
\]
have nonempty intersection. Indeed all their pair distances are at most $1+o(1)$, with one at most $1-\Delta$. To see the uniform margin, put $h=1-(1-\Delta)^2$ and list
$v,w$ first. For probability weights,
\[
 \sum_i\lambda_i^2+2h\lambda_1\lambda_2
 \ge \tfrac{1+h}{2}(\lambda_1+\lambda_2)^2+\sum_{i>2}\lambda_i^2
 \ge \frac1{D-2+2/(1+h)} .
\]
By Lemma~\ref{lem:variance} the squared circumradius is at most
$R^2-h/[D(D+(D-2)h)]+o(1)$. We can thus fix one $s$ for all these
families before choosing $\tau$.

Let $O$ be the union of the small $s$-balls and $O_v$ the subunion for $S_v$. The nerve for $O_v$ is the boundary of a $d$-simplex. Orient its vertices with the anchors first, in a fixed order, followed by $v$. Let $\sigma_v\in H_{d-1}(O_v)$ be the corresponding fundamental class. Nerve equivalences are natural under inclusions of subfamilies by partition of unity maps. Indeed on the smaller union the two maps, with vertices included into the larger nerve, have pointwise supports in one simplex and hence are homotopic by straight interpolation.
For adjacent $v,w$, consider the formal $(d+1)$-simplex
$[y_1,\ldots,y_d,v,w]$. Its facets omitting $v$ or $w$ are absent from
the nerve, but all facets omitting an anchor are present. Put
\[
 T=\sum_{i=1}^d(-1)^{i-1}[y_1,\ldots,\widehat y_i,\ldots,y_d,v,w].
\]
Taking the boundary twice in the formal simplex gives
$\partial T=(-1)^d(\partial[Y,v]-\partial[Y,w])$ in the nerve.
The missing facets themselves are never used in $T$. Hence the images
of $\sigma_v,\sigma_w$ agree in $H_{d-1}(O)$. This equality holds along every auxiliary path, regardless of
its length, in the same open set $O$.

Suppose a component has positive proportion along a subsequence. Choose $v$ in it, fix $\tau>0$ so small that $s<R_v=(1-\tau)R$, and construct $z$ as in Section~\ref{sec:jung}. By \eqref{eq:z} we can choose $w$ in that component with $\dd(z,w)>R+\zeta$.

Let $Q$ be the union of the enlarged balls about $S_v$ of respective radii $R_v+o(1),R_Y+o(1)$ meeting at $z$. Let $P$ be the union of $O$ with the balls around $S_w$ of common radius $R+o(1)$ large enough to contain $c$. Since both enlarged radii at $S_v$ exceed $s$, we have
$O_v\subseteq P\cap Q$. The image of $\sigma_v$ vanishes in
$H_{d-1}(Q)$ by the common point. It also vanishes in $H_{d-1}(P)$ since in $O$ it equals the image of $\sigma_w$, which bounds in the enlarged family around $S_w$.

The set $P$ avoids a fixed-radius neighborhood of $z$. For any
center $a$ of a small ball, the common choice of $c$ gives the uniform bound
\[
 \dd(z,a)\ge\dd(c,a)-\dd(c,z)=R_v+o(1)>s.
\] The enlarged family around $S_w$ avoids it by \eqref{eq:displace}, $R_Y>R$ and $\dd(z,w)>R+\zeta$. Thus the balls comprising $Q$ have no full common intersection in $P$, since their common intersection lies within $o(1)$ of $z$.

Now $H_d(P\cup Q)=0$, so Mayer--Vietoris for these open sets makes the map
\[
                H_{d-1}(P\cap Q)\longrightarrow
                       H_{d-1}(P)\oplus H_{d-1}(Q)
\]
injective. The image of $\sigma_v$ in $H_{d-1}(P\cap Q)$ must vanish. On the other hand, the partition of unity for the enlarged balls
comprising $Q$ restricts to a map $P\cap Q\to\partial\Delta^d$, since
the full intersection is absent there. We do not need a nerve theorem
for the intersections of these balls with $P$. On $O_v$ this map is homotopic to the small-ball nerve map by linear interpolation of the weights. Each small ball is contained in its corresponding enlarged ball, so the support during the interpolation still misses at least one vertex. The image of $\sigma_v$ is therefore nonzero, a contradiction.
\end{proof}

\para{The two-step walk.}
Let $\mu$ be uniform vertex measure. For almost every vertex $j$ the fraction $p_j=(T\ind_{V'})(j)$ of neighbors in $V'$ is bounded below by a positive constant, since $\|T\ind_{V'}-\mu(V')\|_{L^2(\mu)}\le\rho$. By \eqref{eq:joint}, for almost every such $j$ the uniform law on these neighbors has mean distance $\ell_j=A+o(1)$ from $j$. Denote the mean distance of two independent points of this law by $b_j$. Test the probability energy with mass $(\ell_j-1)/\ell_j$ at $j$ and the rest on this law. Since $\ell_j>1$ eventually, we get
\[
                    b_j\le 2\ell_j-\ell_j^2=1-4\Delta+o(1).
\]
A fixed positive fraction of these independent pairs are at distance at most $1-\Delta$. Under a stationary two-step walk, the endpoints therefore have probability bounded away from zero of belonging to the same auxiliary component.

On the other hand this probability is
\[
   \sum_K\langle\ind_K,T^2\ind_K\rangle
       \le\sum_K\big(\mu(K)^2+\rho^2\mu(K)\big)
       \le \max_K\mu(K)+\rho^2=o(1)
\]
by Lemma~\ref{lem:components}, with $K$ ranging over the auxiliary components of $V'$. This contradiction excludes every sequence tending to $A$. Proposition~\ref{prop:rigid} and the definition of $L_d$ now give the strict upper bound in Theorem~\ref{th:dim}.

\section{Weighted edges and cut discrepancy}\label{sec:weighted}
A symmetric probability table $\Pi$ on ordered pairs, with marginal
$\mu$, defines a stationary reversible walk on the support of $\mu$.
Write
\[
       A_{ij}=\Pi_{ij}-\mu_i\mu_j,\qquad
       \eta=\max_{S,T}\left|\sum_{i\in S,j\in T} A_{ij}\right| .
\]
We have $\eta\le\rho$, by the spectral estimate on centered indicators.
The converse fails. An isolated component of vanishing stationary mass,
with independent transitions on each of the two components, gives
$\eta\to0$ and $\rho=1$.

\begin{prop}\label{prop:transfer}
All the constants $L_d$ in Section~\ref{sec:intro}, including $d=\infty$
and $\mathrm P$, are unchanged if we take the numerator to be
$\ell=\sum_{ij}\Pi_{ij}\dd_{ij}$ and replace regular graphs with
$\rho\to0$ by finite symmetric laws with $\eta\to0$.
For each such law and any Ptolemaic table with $C\le1$ one has
\begin{equation}\label{eq:cutdefect}
                 \ell^2+\operatorname{Var}_{\mu\otimes\mu}(\dd)
                            \le \tfrac12+5\eta .
\end{equation}
\end{prop}
\begin{proof}
For the finite estimate, a product $f(x)g(y)$ with $0\le f,g\le1$
has expectations differing by at most $\eta$ under $\Pi$ and
$\mu\otimes\mu$, by integration over level sets. In the right side of
\eqref{eq:weightedPt} replace each of the two edges in turn by independent
vertices. Conditional on the other pair, the integrands separate in
this way. In $U$ one factor even takes values in $[0,1/4]$.
The error in $U+V$ is at most $2(\eta/4+\eta)$, costing $5\eta$
in the bound on $\ell^2$. The estimates for $U,V$
and the final algebra in Theorem~\ref{th:defect} apply to the replaced
terms at $\rho=0$. This proves \eqref{eq:cutdefect}.

\para{Changing the vertex law.}
For the limiting assertion we give a transfer that works even when
the value of $L_d$ is unknown. Discard sites of zero marginal, which
can only lower $C$. The case of zero numerator is immaterial.
The bilinear form with matrix $A$ on two copies of $\ell_\infty$ has
norm at most $4\eta$, by the preceding level-set argument applied to
positive and negative parts. By Grothendieck factorization
\cite[Theorem 2.1, p.~9]{Pisier}, there is a probability $\nu$ such that
\[
                |f^\top A f|\le4K_{\rm G}\eta\sum_i\nu_i f_i^2
                          \quad\text{for all real }f .
\]
Here $K_{\rm G}$ is the real Grothendieck constant. Take the average of
the two measures in the bilinear theorem and use the arithmetic--geometric
mean inequality. For $0<\alpha<1$ put
\[
 \mu'=(1-\alpha)\mu+\alpha\nu,\qquad
 \Pi'=\mu'\otimes\mu'+(1-\alpha)^2 A .
\]
Expanding shows $\Pi'\ge(1-\alpha)^2\Pi$ entrywise, with marginal $\mu'$.
Its norm off constants is at most $4K_{\rm G}\eta/\alpha$ by the quadratic
estimate. Thus with $\alpha\to0$ and $\eta=o(\alpha)$ we retain at least
a factor $(1-\alpha)^2$ of every mean edge length and obtain spectral
mixing.

\para{Replacing weights by simple regular graphs.}
Approximate a fixed finite symmetric table with positive marginals by
rational symmetric probability tables. Both numerator and norm vary
continuously, the latter by conjugation with the square roots of the
marginal weights. For a rational law, split sites into identical copies
in proportion to their marginal weights, sharing each entry uniformly
between the two groups of copies. This preserves the norm, with additional
zero eigenvalues, and preserves both the numerator and $C$. The transition
matrix $P$ on the resulting $m$ sites is rational, symmetric and stochastic.

Use random translations, as in the random Cayley graph method of
Alon and Roichman \cite[Theorem 1]{AR}, now between several fibers.
Let $D$ run through multiples of a common denominator of $P$.
Choose a group $H=\mathbb F_2^l$
with $D^3\le |H|<2D^3$. For every unordered $i,j$ including $i=j$, draw
$DP_{ij}$ independent uniform shifts $s\in H$. Add the matching between
$(i,x)$ and $(j,x+s)$ for each shift. A nonzero diagonal shift is a
fixed-point-free involution, so include each of its edges just once.
At fixed $m$ the probability of a repeated shift within a pair or of a
zero diagonal shift is $O_m(D^2/|H|)$. Otherwise the graph is simple
and $D$-regular.

For functions constant on each fiber, normalized adjacency acts as $P$.
For each nontrivial character $\chi$ of $H$, on functions of the form
$f(i)\chi(x)$ its matrix has entries $D^{-1}\sum_s\chi(s)$.
Before excluding collisions each entry has eighth moment $O(D^{-4})$,
since in the expansion for independent fair signs every index must
occur evenly. The union bound over $m^2|H|$ entries gives probability
$O_m(D^3D^{-4}D^{8/16})=o(1)$ that any magnitude exceeds $D^{-1/16}$.
Thus we can ensure both simplicity and this entry bound. Each such block
has norm at most $mD^{-1/16}=o(1)$ for fixed $m$, and the character spaces span.
Assigning all copies the original point preserves the ratio exactly.
This gives regular graph approximations with arbitrarily small errors.
The reverse implication follows from $\eta\le\rho$.
\end{proof}

\section{Testing only small supports}\label{sec:support}
There is a second use of the realization theorem. Let $C_h$ restrict
the maximum in $C$ to laws with at most $h$ sites, where $2\le h\le\infty$.
Define $L^{(h)}_\infty(G)$ and $L^{(h)}_{\mathrm P}(G)$ by making this
change in the unrestricted and Ptolemaic problems. Put
\[
 b=2-\sqrt2,\qquad T_h=2\lfloor h/2\rfloor/b+(h\bmod 2),\qquad
 \gamma_h=\frac{1-1/T_h}{\sqrt2},\qquad T_\infty=\infty .
\]

\begin{prop}[Support sizes]\label{prop:support}
As $\rho(G)\to0$ and the girth tends to infinity, both
$L^{(h)}_\infty(G)$ and $L^{(h)}_{\mathrm P}(G)$ converge to
$1/(2\gamma_h)$, uniformly over $h$. One sequence of CAT(0) tables
suffices simultaneously.
\end{prop}

\begin{proof}
First take $h<\infty$. Normalize $C_h=1$, so distances are at most one.
The first estimate of \eqref{eq:ptolemy}, which uses no all-law budget,
gives $m\ge\ell/\sqrt2-\sqrt\rho$ uniformly in $h$.
Sample $\lfloor h/2\rfloor$ independent oriented edges and, for odd $h$,
one further independent uniform vertex. On each edge give each endpoint
mass $1/(bT_h)$, and the singleton mass $1/T_h$, combining repetitions.
Within a pair the expected distance is $\ell$, across different blocks
it is $m$. Put $s=\lfloor h/2\rfloor$, $j=h\bmod2$, and $w=1/(bT_h)$.
The expected energy of the law is
\[
  2s w^2\ell+\big(1-4s w^2-j/T_h^2\big)m
       \ \ge\ \ell\gamma_h-o(1),
\]
since $2sbw^2+j/T_h^2=1/T_h$. This proves the upper bound.

For the converse we use a finite inequality from the near-bipartite
problem \cite[Appendix B]{Energy}. We include the shared square
completion for the inequality. The companion also treats equality. Suppose
$c_{ii}=1$, $0\le c_{ij}=c_{ji}\le1$ and
$c_{ij}\ge\min(c_{ik},c_{kj})$ for all triples. For signs $\sigma_i$
and probability weights $\mu$ on $h$ labels the bound is
\begin{equation}\label{eq:parity}
       \sum_{i,j}\mu_i\mu_j\sqrt{1-\sigma_i\sigma_j c_{ij}}
                   \le1-1/T_h .
\end{equation}
Put $D_{ij}=1-\sqrt{1-\sigma_i\sigma_j c_{ij}}$ and
$Q_{ij}=\sigma_i\sigma_j(\sqrt{1+c_{ij}}-1)$. Then $D\ge bI+Q$ entrywise
by concavity of the square root. Also $Q$ is positive semidefinite by
integrating signed block matrices of the equivalence relations $c_{ij}\ge t$
against $\dd\sqrt{1+t}$. Thus $\mu^\top D\mu\ge b\sum_i\mu_i^2\ge b/h$,
which suffices for even $h$.

For odd $h$, take the majority sign to be positive. Descend the nested
threshold partitions as $t$ increases from zero to one, at each split
choosing a child with a positive majority. Pick a positive site $i$ in the
last block. At each threshold its block has nonnegative sign sum even after
removing $i$. Integration against $\dd t$ gives $\sum_{j\ne i}\sigma_j c_{ij}\ge0$.
Thus for $d=(D_{ij})_{j\ne i}$ we have $\|\ind-d\|^2\le h-1$.

List $i$ first and write $\mu=(x,v)$, $\lambda=1/T_h$.
Set $t=\min(x/\lambda,1)$, $z=x-t\lambda$ and $w=\ind-td$.
Then $0\le z\le|x-\lambda|$ and $\|w\|^2\le h-1$ by convexity.
Keep $2t\lambda d^\top v$ in the cross term and bound the rest using
$D\ge bI+Q$. Completing the square gives
\begin{align*}
 \mu^\top D\mu-\lambda
 &\ge (x-\lambda)^2-z^2+bz^2+(z,v)^\top Q(z,v)\\
 &\qquad+b\|v-\lambda w/b\|^2
             +\frac{\lambda^2}{b}\big(h-1-\|w\|^2\big)\ \ge0 .
\end{align*}
Here $\lambda^2(1+(h-1)/b)=\lambda$ and $1-Q_{ii}=b$.
This proves \eqref{eq:parity}.

We construct the tables using the slowly decaying parity correlations
of \cite{Energy}. For $\alpha>0$, on pairs at finite graph distance $k$
the desired entries are
\[
       (-1)^k(1+k)^{-\alpha}
       =\frac1{\Gamma(\alpha)}\int_0^\infty
             (-e^{-s})^k s^{\alpha-1}e^{-s}\,\dd s .
\]
They are zero between components. Approximate this mixture uniformly in
$k$ to error $\alpha$ by a finite probability mixture with all $s>0$.
For instance use equal-probability bins of width at most $\alpha$ in
the cumulative distribution, with an interior representative in each:
the total oscillation of $e^{-ks}$ over the bins is at most one.
At sufficiently large girth Theorem~\ref{th:pathproducts} realizes
each component separately, using full shortest-path products even
beyond $L$. Scale by the square roots of
the mixing weights and take the Euclidean product of the CAT(0) targets.
Squared distances add, so the resulting distances are
$\sqrt{2(1-K_{ij})}$ for the approximating mixture $K$.

Let $\alpha$ decrease to zero slowly enough for all the preceding
thresholds and for girth greater than $4\exp(1/\alpha^2)$.
Then every edge has length $2+o(1)$. On any fixed number of labels
pass to a subsequence along which all magnitudes and signs converge.
The limiting magnitudes $c_{ij}$ satisfy the required inequality since
\[
 (1+\dist_G(i,j))^{-\alpha}
 \ge2^{-\alpha}\min\big\{(1+\dist_G(i,k))^{-\alpha},
                        (1+\dist_G(k,j))^{-\alpha}\big\}.
\]
In each class of positive limiting similarity the distances are eventually
below $\exp(1/\alpha^2)$. The three shortest paths of any triple in
that class form a tree, so their parity signs multiply to one. Choosing
a base site in each class gives the representation $\sigma_i\sigma_j c_{ij}$
for the limiting entries. By compactness of the probability simplex,
\eqref{eq:parity} implies $C_h\le4\gamma_h+o(1)$ for these tables.
Otherwise a violating sequence of weighted blocks would have a violating
limit. This proves the lower bound for each finite $h$.

Finally \eqref{eq:sample} gives $C_h\le C\le hC_h/(h-1)$.
Thus even the even-size estimates alone recover the full limit for
the same tables. Since $T_h$ increases by $1$ or $2/b-1>0$ at each step,
$\gamma_h$ increases to $1/\sqrt2$. Monotonicity in $h$ bounds the
whole tail between a fixed large even size and infinity, giving uniformity.
\end{proof}

\section{What changes for tensor prices?}\label{sec:spectral}
Only this section assumes results on tensor prices.
A spectral point $F$ on a finite set $V$ of at least two tensor parties
over a field is a nonnegative function on tensors, additive under direct
sum, multiplicative under tensor product and monotone under linear maps
at the parties. It sends zero to zero and the scalar unit to one.
For $\varnothing\ne S\subseteq V$ the binary diagonal on $S$ is
$\sum_{b=0}^1\bigotimes_{i\in S}e_b$ with trivial factors elsewhere.
Its shared price $\delta_F(S)$ is the base-two logarithm of its value.
A wire is the case $S=\{i,j\}$, with price $\dd_F(i,j)$.
We have $\delta_F(V)=1$ and $\delta_F(\{i\})=\dd_F(i,i)=0$.
The binary graph tensor is the product of one wire per edge, grouping
factors at each vertex. Write $\tau(G)$ for the base-two logarithm of
its asymptotic tensor rank over the given field.

\begin{prop}[Conditional separation]\label{prop:spectral}
Assume input~1 below over every field and inputs~2 and~3 over the
prime fields $\mathbb F_p$ and $\mathbb Q$. There is an absolute
$\eps>0$ such that over every field, for every finite simple regular
graph of positive degree with $\rho(G)\le1/3+10^{-8}$,
\[
                \tau(G)/|E(G)|\le1/\sqrt2-\eps .
\]
\end{prop}

Our hypotheses are the following statements from the cited preprints.
\begin{enumerate}
\item Strassen's duality and Zhou's copositive constraint
\cite[Theorem 2.15, Lemmas 2.29 and 3.2]{Zhou} give
\[
 \tau(G)=\max_F\sum_{\{i,j\}\in E(G)}\dd_F(i,j),\qquad C(\dd_F)\le1 .
\]
Indeed $\lambda^\top(J-2\dd_F)\lambda\ge0$ for every probability vector
$\lambda$, with $J$ all ones.
\item Wire prices form a pseudometric. One may identify zero-distance
sites and restrict to a positive-diameter subset, dividing its log prices
by its shared price to obtain a spectral point. The quotient embeds with
prices unchanged in a complete geodesic CAT(0) spectral space
\cite[\S2.2, Corollary 3.4 and Theorem 4.3]{EG}. There the diagonal
price $\delta$ depends only on the occupied sites, even with repeated
legs. It is monotone, equals distance on pairs and lies between
the diameter and the length of any spanning tree.
\item Diagonal prices in this extension are jointly convex along simultaneous
geodesics of the legs and satisfy
$\delta(A\cup B)+\delta(A\cap B)\le\delta(A)+\delta(B)$
for intersecting finite sets \cite[Corollary 3.4 and Proposition 5.2]{EG}.
See \cite[Lemma~3.7]{Zhou}.
\end{enumerate}
In the notation of \cite[\S2.3]{Tomar} we use parts of (H1), (H5) and (H6).
We use neither (H2) nor (H3) separately and replace (H9) by a
ten-segment comparison. This concerns only our direct inputs.

\begin{proof}
Restrict each maximizing point to tensors over its prime field.
The axioms persist, and all binary wires and diagonals retain their
prices. By input~2 the resulting table is Ptolemaic.

\para{Six sites.}
If the gap failed, input~1 and Proposition~\ref{prop:endpoint} would give
a sequence with $\ell\to1/\sqrt2$ and $v\to0$.
Then $m\to1/2$ by \eqref{eq:ptolemy}, and \eqref{eq:concentrate}
gives edge lengths tending to $1/\sqrt2$ in probability. Sample three
independent oriented edges. Each of the twelve cross distances has the
independent-pair law, hence tends to $1/2$ in probability. We can thus
select six sites approaching the distances of $\{\pm a e_i:1\le i\le3\}$
for $a=1/(2\sqrt2)$. Compare the cube in \cite[Lemma 2]{Korten} and
the tree metric comparison for explicit families in
\cite[Theorem A(ii)]{TreeGap}. Here the obstruction is the scale at a
given shared price.

Pass to a subsequence on which the six-site prices converge to
$D_*\in(0,1]$, by the diameter bound and monotonicity. Normalize
each six-party restriction by its own shared price. As in
\cite[Lemma 7.1]{EG}, pass to a fixed prime field or to characteristics
tending to infinity. In the latter case evaluate rational tensors by
reduction modulo primes avoiding the denominators. In either case
there are countably many tensors in standard bases and each evaluation
is bounded by the product of the dimensions by rank-one expansion.
Extract simultaneous limits. Each direct sum, product and witnessing
linear restriction uses finitely many field operations, so the limits
define a spectral point over the fixed field or $\mathbb Q$.
Input~2 gives six sites of shared price one in a complete CAT(0)
spectral space with the distances of $\{\pm r e_i\}$ for $r=a/D_*$.

\para{The solid octahedron.}
We show that any nontrivial finite Euclidean set $S=-S$ embedded isometrically in
a complete CAT(0) space spans its Euclidean hull (compare \cite[\S4.4]{EG}). Adjoin the midpoint $o$ of one nontrivial antipodal pair.
The midpoint inequality gives $\dd(o,y)\le |y|$ for all $y\in S$.
Applying this to both $y,-y$ gives equality and a common midpoint.
For an old $u$, use $tu$ to denote the point on $[-u,u]$ at parameter
$(t+1)/2$, $-1\le t\le1$. For any old $v$, the function
$\dd(tu,v)^2-|tu-v|^2$ is convex by CAT(0) squared convexity and
zero at $-1,0,1$, hence identically zero.

For distinct $u,v\in S$ take the midpoint $m$ of $u,v$, using $m$
also for its Euclidean counterpart. The convex function
$H(t)=\dd(tu,m)^2-|tu-m|^2$ is nonpositive by the midpoint inequality.
It vanishes at $1$. If $u=0$ it is constant. Otherwise the reverse
triangle inequality gives
$\dd(tu,m)\ge |tu-v|-|u-v|/2$, whose right side agrees with $|tu-m|$
to first order at $t=1$ by differentiation. Thus $H'_-(1)=0$.
Convexity gives $H\equiv0$, in particular $\dd(o,m)=|m|$.
For each old $y$, midpoint convexity gives $\dd(m,\pm y)\le|m\mp y|$.
Both bounds are equalities by
\[
               \dd(m,y)^2+\dd(m,-y)^2\ge2|m|^2+2|y|^2.
\]
For the midpoint $m'$ of $-u,-v$, the quadrilateral inequality on
$u,m,m',-v$ yields
\[
 \dd(m,m')^2\ge|u+m|^2+|v+m|^2-|u+v|^2-|u-v|^2/2=4|m|^2 .
\]
The reverse bound holds through $o$. Thus new antipodes also have
common midpoint $o$. Midpoint upper bounds between new points,
followed by the same antipodal lower bound, give all mutual Euclidean
distances, including coincidences. Iterate and complete. Uniqueness of
geodesics makes the resulting Euclidean convex hull convex in the target.

\para{A local price on polytopes.}
Put $P=\operatorname{conv}\{\pm e_i:1\le i\le3\}$. We have just
embedded $rP$ isometrically. We adapt the first variation in
\cite[proof of Theorem 4.2]{ATG} and the segment argument in
\cite[proof of Theorem 5.3]{EG}, without using either mean-width
formula. For any nonempty polytope $K=\operatorname{conv}E$ in $\R^3$,
with $E$ finite, put
\[
                 w(K)=\lim_{t\downarrow0}\frac{\delta(tE)}{t}.
\]
Every fixed finite configuration fits in $rP$ for small enough $t$.
The numerator is convex in $t$ and zero at zero, so the quotient is
nondecreasing and the limit exists. In particular $r w(P)\le1$.

Adding a leg at an occupied site costs nothing. By convexity in that
leg the same holds throughout the hull, using monotonicity for the
reverse inequality. Passing to the union of two generating sets shows
that $w$ is well defined. It is monotone and positively homogeneous.
For fixed $K$, the function $x\mapsto w(K+x)$ is convex on all of
$\R^3$ by simultaneous translation of the legs before taking the limit.
It is bounded above by the length of a fixed spanning tree on $E$,
hence constant. To see that $w(K+L)\le w(K)+w(L)$ for Minkowski
addition, index legs by all pairs of vertices $(x,y)$ of $K,L$.
Interpolate from $tx$ to $ty$ on each leg. The midpoint hull is
$t(K+L)/2$, so the assertion follows by convexity and homogeneity.

In fact $w(K+[0,v])=w(K)+|v|$. The upper bound follows from the wire
price. For an integer $m\ge1$ adjoin the sets $t((E+jv)\cup(E+(j+1)v))$
in order for $0\le j<m$, taking $t$ sufficiently small. After the first step
each overlap contains $t(E+jv)$. With $E_j=t(E+jv)$, input~3 and
monotonicity give
\[
 \delta\Big(\bigcup_{j=0}^m E_j\Big)
 \le \sum_{j=0}^{m-1}\delta(E_j\cup E_{j+1})
                   -\sum_{j=1}^{m-1}\delta(E_j).
\]
The union spans $t(K+[0,mv])$ and contains two points at distance
$tm|v|$. Divide by $t$ and let $t\downarrow0$ with $m$ fixed.
Translation invariance of $w$ gives
\[
 m|v|\le w(K+[0,mv])
 \le w(K)+m\big(w(K+[0,v])-w(K)\big).
\]
Divide by $m$ and let $m\to\infty$. This proves the reverse inequality.

\para{Ten segments.}
Put $A=[-1/3,1/3]^3$. Let $Z$ be the sum of the ten segments
$[-u/6,u/6]$ for $u=e_i\pm e_j$ ($i<j$) and $u=e_1\pm e_2\pm e_3$
with independent signs. We claim $Z\subseteq P+A$. Write $h_K$ for
the support function of $K$. By signed permutation symmetry take
a direction with coordinates $x\ge y\ge z\ge0$. Summing the absolute
inner products with the ten generators gives
\[
 3h_Z=2x+y+\max\{2x,x+y+z\}\le4x+y+z=3h_{P+A}.
\]
Indeed the six two-coordinate vectors contribute $2x+y$ and the
other four contribute $(3x+y+z+|x-y-z|)/2$. Thus $Z\subseteq P+A$.
The six segments of length $\sqrt2/3$ and four of length $\sqrt3/3$
give $w(Z)$ by addition, while the three sides generating $A$ have
total length two. Monotonicity and subadditivity yield
\[
 w(P)\ge w(Z)-w(A)=2\sqrt2+\frac4{\sqrt3}-2>2\sqrt2 .
\]
Thus $r w(P)>1/D_*\ge1$, contradicting $r w(P)\le1$.
\end{proof}

Zhou's spectral question and the $1/2+O(\rho)$ estimate for the exponent
remain open here, as do the exact values of $L_d$ for $d\ge2$.

\end{document}